\documentclass[11pt]{amsart}
\usepackage{fullpage}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{xcolor}
\definecolor{Navy}{RGB}{30, 70, 235}
\definecolor{Green}{RGB}{0, 128, 0}
\definecolor{Brick}{RGB}{180, 40, 30}
\IfFormatAtLeastTF{2026-06-01}{%
  \newcommand{\newsharedtheorem}[2]{\newtheorem{#1}[theorem]{#2}}%
}{%
  \usepackage{aliascnt}
  \newcommand{\newsharedtheorem}[2]{%
    \newaliascnt{#1}{theorem}%
    \newtheorem{#1}[#1]{#2}%
    \aliascntresetthe{#1}}%
}
\usepackage{tikz}
\usetikzlibrary{positioning}
\usepackage[colorlinks=true,citecolor=Green,linkcolor=Navy,urlcolor=blue]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newsharedtheorem{lemma}{Lemma}
\newsharedtheorem{proposition}{Proposition}
\newsharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\newsharedtheorem{definition}{Definition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\numberwithin{equation}{section}

\crefname{equation}{}{}
\crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{figure}{Figure}{Figures}
\crefname{table}{Table}{Tables}
\crefname{section}{Section}{Sections}
\crefname{subsection}{Section}{Sections}
\crefname{enumi}{}{}

\newcommand{\defeq}{:=}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\ind}[1]{\mathbf{1}\{#1\}}

\DeclareMathOperator{\Cov}{Cov}
\allowdisplaybreaks

\title[Counterexamples to random-cluster negative correlation]{Counterexamples to negative correlation in the random-cluster model for \texorpdfstring{\lowercase{$0 \le q < 1$}}{0 <= q < 1}}
\author{}
\date{}

\begin{document}

\begin{abstract}
We construct finite simple graphs in which two edges are positively correlated in the homogeneous random-cluster model for sufficiently small $q > 0$, as well as under the uniform measure on connected spanning subgraphs.
This refutes the random-cluster negative-correlation conjecture in the regime $0 \le q < 1$, including conjectures of Grimmett and Winkler (2004) and Semple and Welsh (2008).
By matroid duality, we also obtain regular basis-Rayleigh matroids whose uniform measures on independent sets violate negative correlation, refuting a conjecture of Wagner (2008).
The corresponding negative-correlation conjecture for spanning forests of graphs remains open.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The random-cluster model and negative correlation conjectures}

Let $G = (V, E)$ be a finite undirected multigraph with $n = |V|$ vertices and $m = |E|$ edges.
For an edge subset $A \subseteq E$, let $\kappa(A)$ denote the number of connected components of the spanning subgraph $(V, A)$, isolated vertices included.
Given a \emph{cluster weight} $q > 0$ and positive \emph{edge weights} $\boldsymbol{\gamma} = (\gamma_g)_{g \in E} \in \RR_{>0}^E$ with $\gamma(A) \defeq \prod_{g \in A} \gamma_g$ (taking $\gamma(\varnothing) \defeq 1$), the \emph{random-cluster partition function} and \emph{random-cluster measure}~\cite{FK72,Gri06} on $G$ are defined by
\begin{align*}
  Z_G(q, \boldsymbol{\gamma}) \defeq \sum_{A \subseteq E} q^{\kappa(A)} \gamma(A)
  \quad\text{and}\quad
  \mu_{G, q, \boldsymbol{\gamma}}(A) \defeq \frac{q^{\kappa(A)} \gamma(A)}{Z_G(q, \boldsymbol{\gamma})} \quad (A \subseteq E).
\end{align*}
Letting $p_g \defeq \gamma_g / (1 + \gamma_g) \in (0, 1)$ for each $g \in E$, so that $\gamma_g = p_g / (1 - p_g)$, yields the equivalent bond-percolation parameterisation $\mu_{G, q, \boldsymbol{\gamma}}(A) \propto q^{\kappa(A)} \prod_{g \in A} p_g \prod_{g \in E \setminus A} (1 - p_g)$.
When every edge carries the same weight $\gamma_g = \gamma > 0$, we write $\mu_{G, q, \gamma}$ and call the model \emph{homogeneous}.

At $q = 1$, the factor $q^{\kappa(A)}$ is constant and $\mu_{G, 1, \boldsymbol{\gamma}}$ is independent bond percolation.
For $q \ge 1$, the Fortuin--Kasteleyn--Ginibre (FKG) lattice condition holds~\cite{FKG71}, so $\mu_{G, q, \boldsymbol{\gamma}}$ is positively associated and any two edges $e, f \in E$ satisfy $\Cov_{\mu_{G, q, \boldsymbol{\gamma}}}(\ind{e \in A}, \ind{f \in A}) \ge 0$.
In the complementary regime $0 < q < 1$, given the configuration on $E \setminus \{g\}$, the conditional odds of opening an edge $g$ are $\gamma_g / q > \gamma_g$ when its endpoints lie in distinct components and $\gamma_g$ when they are already connected.
Opening other edges can connect the endpoints of $g$ and remove this $1/q > 1$ advantage, suggesting repulsive dependence among edges.
A longstanding conjecture in probability and combinatorics~\cite{Pem00,GW04,Sok05,Gri06,SW08,KN10} asserts that for every finite graph $G$, every positive weight vector $\boldsymbol{\gamma} \in \RR_{>0}^E$, every $q \in (0, 1)$, and every pair of distinct edges $e, f \in E$,
\begin{align}\label{eq:neg-cor-conj}
  \Cov_{\mu_{G, q, \boldsymbol{\gamma}}}(\ind{e \in A}, \ind{f \in A}) \le 0,
\end{align}
with a stronger version~\cite{GW04,KN10} asserting full negative association for increasing events depending on disjoint edge sets.

As $q \downarrow 0$, the random-cluster measure admits three distinct combinatorial limits depending on how $\boldsymbol{\gamma}$ scales with $q$~\cite[Section~4]{GW04} (see also~\cite[Section~1.5]{Sok05} and~\cite[Section~3]{SW08}):
\begin{enumerate}[label=(\roman*)]
\item \emph{Connected spanning subgraphs ($q \downarrow 0$ at fixed weights).}
  Assume $G$ is connected, hold $\boldsymbol{\gamma} \in \RR_{>0}^E$ fixed, and let $q \downarrow 0$.
  Only configurations with $\kappa(A) = 1$ survive in $q^{-1} Z_G(q, \boldsymbol{\gamma})$, yielding the \emph{connected-spanning-subgraph partition function} and measure
  \begin{align}\label{eq:conn-def}
    C_G(\boldsymbol{\gamma}) \defeq \sum_{\substack{A \subseteq E \\ \kappa(A) = 1}} \gamma(A)
    \quad\text{and}\quad
    \mu_{G, 0, \boldsymbol{\gamma}}(A) \defeq \frac{\gamma(A)\,\ind{\kappa(A) = 1}}{C_G(\boldsymbol{\gamma})}.
  \end{align}
  When $\gamma_g = 1$ for all $g \in E$, the measure $\mu_{G, 0, 1}$ is the uniform distribution on connected spanning subgraphs of $G$.
\item \emph{Unrooted spanning forests ($q \downarrow 0$ with $\gamma_g = q \beta_g$).}
  Fix $\boldsymbol{\beta} = (\beta_g)_{g \in E} \in \RR_{>0}^E$ and set $\gamma_g = q \beta_g$.
  Letting $\ell(A) \defeq |A| - |V| + \kappa(A) \ge 0$ denote the cycle rank of $(V, A)$, we have $q^{-|V|} Z_G(q, q \boldsymbol{\beta}) = \sum_{A \subseteq E} q^{\ell(A)} \beta(A)$, which converges as $q \downarrow 0$ to the \emph{forest partition function} and \emph{arboreal gas} (or weighted spanning-forest) measure
  \begin{align}\label{eq:forest-def}
    F_G(\boldsymbol{\beta}) \defeq \sum_{\substack{A \subseteq E \\ \ell(A) = 0}} \beta(A)
    \quad\text{and}\quad
    \nu_{G, \boldsymbol{\beta}}(A) \defeq \frac{\beta(A)\,\ind{\ell(A) = 0}}{F_G(\boldsymbol{\beta})}.
  \end{align}
\item \emph{Spanning trees ($q \downarrow 0$ and $\gamma_g \downarrow 0$ with $q / \gamma_g \to 0$).}
  Scaling $\gamma_g = \tau \beta_g$ and letting $q \downarrow 0$ faster than $\tau^{|V|}$ concentrates the measure on spanning trees of a connected graph $G$, where pairwise negative correlation (and determinantal strong Rayleigh structure) has been known since Kirchhoff and Brooks, Smith, Stone, and Tutte~\cite{BSST40,BP93}.
\end{enumerate}

Grimmett and Winkler formulated pairwise edge negative correlation for the uniform forest measure $\nu_{G, 1}$ on every finite graph $G$ and for the uniform connected-spanning-subgraph measure $\mu_{G, 0, 1}$ on every finite connected graph $G$ in~\cite[Conjecture~1.1]{GW04}, and discussed the stronger negative-association property immediately afterwards.
Semple and Welsh~\cite[Conjectures~1.1 and~1.2]{SW08} formulated the two assertions separately and extended them to matroids, asking which matroids satisfy pairwise negative correlation under weighted independent-set measures (\emph{$I$-Rayleigh}) and weighted spanning-set measures (\emph{$S$-Rayleigh}).
In this hierarchy, Wagner~\cite[Conjecture~5.11]{Wag08} conjectured that graphic matroids, regular matroids, sixth-root-of-unity matroids, matroids with the half-plane property, and basis-Rayleigh ($B$-Rayleigh) matroids are all $I$-Rayleigh.

\subsection{Main results}

We show that the universal negative-correlation conjecture~\eqref{eq:neg-cor-conj} for $0 < q < 1$, its connected-spanning-subgraph counterpart at $q = 0$ (both weighted and uniform), and Wagner's conjecture for regular matroids are all false.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  scale=1.05,
  vertex/.style={circle, draw=black, fill=white, inner sep=1.8pt, minimum size=17pt, font=\small},
  heavy/.style={draw=black!80, line width=0.9pt},
  light/.style={draw=black!55, densely dashed, line width=0.75pt},
  marked/.style={draw=Brick, line width=1.8pt}
]
  \node[vertex] (x)  at (-3.2,  0.0) {$x$};
  \node[vertex] (u1) at (-1.1,  1.4) {$u_1$};
  \node[vertex] (u2) at (-1.1,  0.0) {$u_2$};
  \node[vertex] (u3) at (-1.1, -1.4) {$u_3$};
  \node[vertex] (w1) at ( 1.4,  1.4) {$w_1$};
  \node[vertex] (w2) at ( 1.4,  0.0) {$w_2$};
  \node[vertex] (w3) at ( 1.4, -1.4) {$w_3$};
  \node[vertex] (y)  at ( 3.5,  0.0) {$y$};

  \foreach \i in {1,2,3} {
    \foreach \j in {1,2,3} {
      \draw[heavy] (u\i) -- (w\j);
    }
  }

  \draw[light] (x) -- (u1);
  \draw[light] (x) -- (u2);
  \draw[heavy] (x) -- node[below left, pos=0.52, font=\footnotesize] {$\lambda$} (u3);

  \draw[light] (y) -- (w1);
  \draw[light] (y) -- (w2);
  \draw[light] (y) -- (w3);

  \draw[marked] (u1) -- node[left, font=\small, text=Brick] {$e$} (u2);
  \draw[marked] (x) .. controls (-2.4, 2.55) and (2.7, 2.55) .. node[above, font=\small, text=Brick] {$f$} (y);
\end{tikzpicture}
\caption{The eight-vertex, seventeen-edge simple graph $G$.
Thin solid edges (the nine edges of $K_{U, W}$ and the single spoke $x u_3$) have weight $\lambda$, dashed edges (the five spokes $x u_1, x u_2, y w_1, y w_2, y w_3$) have weight $\lambda^2$, and the two thick red marked edges $e = u_1 u_2$ (weight $\lambda$) and $f = x y$ (weight $\lambda^2$) are vertex-disjoint.}
\label{fig:graph}
\end{figure}

To state the construction explicitly, let $G = (V, E)$ be the simple graph with eight vertices and seventeen edges depicted in \Cref{fig:graph}.
Specifically, let $U \defeq \{u_1, u_2, u_3\}$ and $W \defeq \{w_1, w_2, w_3\}$ be disjoint three-vertex sets, let $x$ and $y$ be two additional apex vertices so that $V = U \cup W \cup \{x, y\}$, let $e \defeq u_1 u_2$ and $f \defeq x y$ be two vertex-disjoint marked edges, and let the fifteen background edges be
\begin{align}\label{eq:bg-edges}
  E(H) \defeq \{u_i w_j : i, j \in \{1, 2, 3\}\} \cup \{x u_1, x u_2, x u_3\} \cup \{y w_1, y w_2, y w_3\},
\end{align}
where $H \defeq (V, E(H)) = G \setminus \{e, f\}$.
For any parameter $\lambda > 0$, define the two-level edge-weight vector $\boldsymbol{\gamma}(\lambda) = (\gamma_g(\lambda))_{g \in E}$ on $G$ by
\begin{align}\label{eq:two-level-weights}
  \gamma_g(\lambda) \defeq
  \begin{cases}
    \lambda & \text{if } g \in \{u_i w_j : i, j \in \{1, 2, 3\}\} \cup \{x u_3, e\}, \\
    \lambda^2 & \text{if } g \in \{x u_1, x u_2, y w_1, y w_2, y w_3, f\},
  \end{cases}
\end{align}
assigning weight $\lambda$ to eleven edges and weight $\lambda^2$ to six edges.

\begin{theorem}\label{thm:rc}
Let $G = (V, E)$ be the eight-vertex, seventeen-edge simple graph with vertex-disjoint edges $e = u_1 u_2$ and $f = x y$ and edge weights $\boldsymbol{\gamma}(\lambda)$ defined in~\eqref{eq:two-level-weights}.
For every $\lambda \in (0, 1/100]$, under the random-cluster measure $\mu_{G, \lambda^4, \boldsymbol{\gamma}(\lambda)}$ with cluster weight $q = \lambda^4 \in (0, 10^{-8}]$, we have
\begin{align*}
  \Cov_{\mu_{G, \lambda^4, \boldsymbol{\gamma}(\lambda)}}(\ind{e \in A}, \ind{f \in A}) > 0.
\end{align*}
In particular, at $\lambda = 1/100$ (where $q = 10^{-8}$ and every edge weight equals $10^{-2}$ or $10^{-4}$),
\begin{align*}
  \Cov_{\mu_{G, 10^{-8}, \boldsymbol{\gamma}(1/100)}}(\ind{e \in A}, \ind{f \in A}) = 9.217468414162535\ldots \times 10^{-10} > 0.
\end{align*}
\end{theorem}

Because the individual edge indicators $\ind{e \in A}$ and $\ind{f \in A}$ are increasing functions depending on disjoint coordinate sets $\{e\}$ and $\{f\}$, \Cref{thm:rc} also refutes universal negative association~\cite{GW04,KN10} for the $0 < q < 1$ random-cluster model.
In \Cref{thm:rc}, the cluster weight $q = \lambda^4$ varies together with $\boldsymbol{\gamma}(\lambda)$, so letting $q \downarrow 0$ along that curve also sends $\lambda \downarrow 0$.
Holding $\lambda \in (0, 1/100]$ fixed instead and extracting the coefficient of $q$ in each sector as $q \downarrow 0$ requires a separate Rayleigh-difference calculation (\Cref{sec:certificates}) and yields a counterexample for connected spanning subgraphs.

\begin{theorem}\label{thm:connected}
Let $G = (V, E)$ and $\boldsymbol{\gamma}(\lambda)$ be as in \Cref{thm:rc}.
For every $\lambda \in (0, 1/100]$, under the connected-spanning-subgraph measure $\mu_{G, 0, \boldsymbol{\gamma}(\lambda)}$ defined in~\eqref{eq:conn-def}, we have
\begin{align*}
  \Cov_{\mu_{G, 0, \boldsymbol{\gamma}(\lambda)}}(\ind{e \in A}, \ind{f \in A}) > 0.
\end{align*}
In particular, at $\lambda = 1/100$,
\begin{align*}
  \Cov_{\mu_{G, 0, \boldsymbol{\gamma}(1/100)}}(\ind{e \in A}, \ind{f \in A}) = 9.438685544466864\ldots \times 10^{-10} > 0.
\end{align*}
\end{theorem}

The sign of $\Cov(\ind{e \in A}, \ind{f \in A})$ depends only on the fifteen background weights on $H = G \setminus \{e, f\}$, and not on the positive weights $\gamma_e, \gamma_f > 0$ assigned to the two marked edges (\Cref{lem:rayleigh}).
Replacing the fifteen background edges of $H$ by series-parallel gadgets of common edge weight preserves the cluster weight $q$ and converts both \Cref{thm:rc} and \Cref{thm:connected} into homogeneous (unweighted) simple-graph counterexamples.

\begin{corollary}\label{cor:homogeneous}
The following hold for homogeneous random-cluster measures and uniform connected spanning subgraphs:
\begin{enumerate}[label=(\alph*)]
\item For every cluster weight $q \in (0, 10^{-8}]$ and every common edge weight $\gamma > 0$ (equivalently, every common bond probability $p = \gamma / (1 + \gamma) \in (0, 1)$, including $p = 1/2$), there exists a finite simple graph $G'$ with two vertex-disjoint edges $e, f \in E(G')$ such that
  \begin{align*}
    \Cov_{\mu_{G', q, \gamma}}(\ind{e \in A}, \ind{f \in A}) > 0.
  \end{align*}
\item Subdividing the ten weight-$10^{-2}$ background edges of $H$ into paths of length $100$ and the five weight-$10^{-4}$ background edges of $H$ into paths of length $10{,}000$ produces an explicit simple graph $G_{\mathrm{unif}}$ with $|V(G_{\mathrm{unif}})| = 50{,}993$ vertices and $|E(G_{\mathrm{unif}})| = 51{,}002$ edges such that, under the uniform measure $\mu_{G_{\mathrm{unif}}, 0, 1}$ on connected spanning subgraphs of $G_{\mathrm{unif}}$,
  \begin{align*}
    \Cov_{\mu_{G_{\mathrm{unif}}, 0, 1}}(\ind{e \in A}, \ind{f \in A}) > 0.
  \end{align*}
\end{enumerate}
\end{corollary}

Part~(b) of \Cref{cor:homogeneous} refutes the connected-spanning-subgraph part of~\cite[Conjecture~1.1]{GW04} and~\cite[Conjecture~1.2]{SW08}.
Passing from connected spanning subgraphs of $G$ and $G_{\mathrm{unif}}$ to their edge complements gives independent sets of the dual cographic matroids $M(G)^*$ and $M(G_{\mathrm{unif}})^*$, which are regular matroids and therefore $B$-Rayleigh, balanced~\cite{FM92}, and half-plane-property matroids~\cite{COSW04}.

\begin{corollary}\label{cor:matroids}
The graphic matroid $M(G)$ of rank $7$ and corank $10$ on $17$ elements is neither $S$-Rayleigh nor $Z$-Rayleigh.
Its dual cographic matroid $M(G)^*$ of rank $10$ and corank $7$ is a regular (hence $B$-Rayleigh) matroid that is not $I$-Rayleigh, and the cographic regular matroid $M(G_{\mathrm{unif}})^*$ violates pairwise negative correlation even under the uniform distribution on its independent sets.
\end{corollary}

\Cref{cor:matroids} refutes Wagner's conjecture~\cite[Conjecture~5.11(c)--(f)]{Wag08} (restated for regular matroids in~\cite[Conjecture~14.15]{FM26}) and answers affirmatively the question of Semple and Welsh~\cite[Section~5]{SW08} on whether a $B$-Rayleigh matroid can fail to be $I$-Rayleigh or $S$-Rayleigh.
Because both regular matroids and $B$-Rayleigh matroids contain all graphic and cographic matroids, both classes fail $S$-Rayleigh (via $M(G)$) as well as $I$-Rayleigh (via $M(G)^*$), whereas universal $S$-Rayleigh for cographic matroids is equivalent by duality (\Cref{lem:matroid-duality}) to universal $I$-Rayleigh for graphic matroids, the open forest problem.

Several scope boundaries deserve emphasis right away.
First, \Cref{thm:rc} and \Cref{cor:homogeneous}(a) establish positive covariance for small cluster weights $q \in (0, 10^{-8}]$.
Whether pairwise negative correlation holds at a fixed moderate cluster weight such as $q = 1/2$ remains open, and we make no claim that $n = 8$ or $m = 17$ is minimal.
Second, while \Cref{thm:rc} already operates on an eight-vertex graph, the parallel path-bundle reduction in \Cref{cor:homogeneous}(a) is an existence construction producing a much larger simple graph.
Third, and most importantly, our construction does \emph{not} refute the spanning-forest negative-correlation conjecture~\cite{Kah00,GW04,SW08,KN10}: under the forest scaling~\eqref{eq:forest-def}, the exact same graph $G$ satisfies strict pairwise negative correlation between $e$ and $f$ across the entire four-parameter symmetric weight family containing~\eqref{eq:two-level-weights} (\Cref{prop:forest}), and because $G$ contains $K_{3,3}$ as a subgraph, its cographic matroid $M(G)^*$ is non-graphic and cannot be realised as the forest matroid of another graph.

\subsection{Related work and recent partial progress}

To situate \Cref{thm:rc,thm:connected} and \Cref{cor:homogeneous,cor:matroids}, we survey both the classical correlation hierarchy for graphs and matroids and a recent wave of partial positive results on arXiv.
\Cref{tab:status} summarises the resulting status of the main conjectures.

\begin{table}[t]
\centering
\small
\caption{Status of pairwise negative correlation conjectures for edges or matroid elements under positive weights (and uniform specialisations where noted).}
\label{tab:status}
\begin{tabular}{p{0.50\textwidth}p{0.13\textwidth}p{0.29\textwidth}}
\toprule
Model or matroid class & Status & Reference \\
\midrule
Spanning trees of any graph ($q \downarrow 0$ tree limit) & Holds & \cite{BSST40,BP93} \\
Matroids of rank $\le 3$ or corank $\le 3$ ($Z$-Rayleigh, $0 < q \le 1$) & Holds & \cite{ZZ26} \\
Series-parallel ($K_4$-minor-free) graphs ($0 < q \le 1$) & Holds & \cite{SW08,Man11,Eri12} \\
Complete graph $K_n$: uniform random forest, all $n \ge 2$ & Holds & \cite{Sta11,Gup26} \\
Complete graph $K_n$: connected subgraphs (homogeneous $\gamma \ge 1$), all $n$ & Holds & \cite{TZ26a,CR26} \\
Complete graph $K_n$: $0 < q < 1$, homogeneous $\gamma \ge 1$, all $n$ & Holds & \cite{CR26} \\
Regular expanders ($d_n \to \infty$, all sufficiently large $n$, fixed $p$, $0 \le q < 1$, $\operatorname{dist}(e, f) = o(d_n / \log d_n)$) & Holds & \cite{TZ26b} \\
Random-cluster $0 < q < 1$, arbitrary graph, positive weights & \textbf{False} & \textbf{\Cref{thm:rc}} \\
Random-cluster $0 < q < 1$, arbitrary graph, homogeneous weights & \textbf{False} & \textbf{\Cref{cor:homogeneous}(a)} \\
Connected spanning subgraphs ($q = 0$, connected $G$), positive weights & \textbf{False} & \textbf{\Cref{thm:connected}} \\
Uniform connected spanning subgraphs ($q = 0$, $\gamma = 1$, connected $G$) & \textbf{False} & \textbf{\Cref{cor:homogeneous}(b)} \\
Graphic $S$-Rayleigh and cographic $I$-Rayleigh matroids & \textbf{False} & \textbf{\Cref{cor:matroids}} \\
Regular and $B$-Rayleigh matroids: $I$- and $S$-Rayleigh & \textbf{False} & \textbf{\Cref{cor:matroids}} \\
Unrooted forests (graphic $I$-Rayleigh / cographic $S$-Rayleigh) & Open & \cite{Kah00,GW04,SW08,CR26} \\
Random-cluster at fixed moderate $q$ (e.g.\ $q = 1/2$) & Open & \cite{GW04,Gri06,NP25} \\
\bottomrule
\end{tabular}
\end{table}

\subsubsection*{Stronger polynomial properties and earlier distinct counterexamples}
Several properties strictly stronger than~\eqref{eq:neg-cor-conj} were already known to fail on small examples without violating positive-weight pairwise negative correlation on graphs.
Borcea, Br{\"a}nd{\'e}n, and Liggett~\cite{BBL09} developed the theory of real stable (strongly Rayleigh) polynomials, showing that basis generating polynomials of regular matroids (and hence spanning-tree polynomials~\cite{COSW04}) are real stable, whereas for $0 < q < 1$ the random-cluster polynomial of the four-cycle $C_4$ is Rayleigh on $\RR_{>0}^E$ yet fails to be real stable because its Rayleigh difference takes negative values at mixed-sign real arguments~\cite[Section~3.4]{BBL09}.
Similarly, Royle and Sokal~\cite{RS04} disproved the Brown--Colbourn conjecture on complex roots of reliability ($q = 0$ connected-subgraph) polynomials, while $K_4$ already separates complex zero-freeness and coefficientwise Rayleigh positivity from positive-weight Rayleigh inequalities~\cite{SW08}.
For non-regular matroids, Seymour and Welsh~\cite{SW75} constructed the eight-element binary matroid $S_8$ whose basis measure violates pairwise negative correlation (see also~\cite{FM92,CW06}).
Finally, an example of Seymour, Winkler, and Sudan~\cite{FM92}, recorded in~\cite[Example~2]{HSW22}, shows that uniform \emph{fixed-size} ($k$-edge) forests of a graph can have positively correlated edges (specifically, six-edge forests of $K_{2,5}$ augmented by the hub edge $e$ and a pendant edge $f$ have covariance $1/576 > 0$), whereas in the full unrooted forest measure $\nu_{G, \boldsymbol{\beta}}$ a pendant edge is independent of all other edges (\Cref{sec:forests}).

On the positive side, minor closure holds for the $I$-Rayleigh and $S$-Rayleigh properties~\cite[Proposition~3.5]{SW08} as well as the $Z$-Rayleigh property~\cite[Proposition~31(1)]{Man11}, and these properties are preserved under series-parallel extensions~\cite{SW08,Man11}.
Further, Cocks~\cite{Coc08} showed that the universal weighted and unweighted formulations are equivalent within matroid classes closed under series and parallel extensions at $q = 0$.
Mani~\cite{Man11} proved that series-parallel, Fano, and non-Fano matroids are $Z$-Rayleigh, and Erickson~\cite{Eri12} gave sum-of-squares certificates for forests of series-parallel graphs and proved that all regular matroids are $I$-Rayleigh if and only if all binary $B$-Rayleigh matroids are $I$-Rayleigh.

\subsubsection*{Lorentzian polynomials and universal multiplicative bounds}
For every $q \in (0, 1]$, Br{\"a}nd{\'e}n and Huh~\cite[Theorem~4.10]{BH20} proved that the homogenised multivariate Tutte polynomial of any matroid (and hence the homogenisations of the random-cluster partition function and of its $q \downarrow 0$ connected and forest limits) is Lorentzian.
Anari, Liu, Oveis Gharan, Vinzant, and Vuong~\cite{ALOVV21} established related log-concavity and approximate exchange properties for matroid independent-set and forest polynomials.
Log-concavity of Lorentzian polynomials yields universal $2$-negative correlation, $\Pr[e \in A, f \in A] \le 2\,\Pr[e \in A]\Pr[f \in A]$, for all finite graphs, all positive weights, and all $q \in (0, 1]$, as well as at $q = 0$ under $\mu_{G, 0, \boldsymbol{\gamma}}$ on connected finite graphs and under the forest measure $\nu_{G, \boldsymbol{\beta}}$.
Very recently, Tang and Zhang~\cite{TZ26c} sharpened this universal bound for $q \in [0, 1]$ on arbitrary finite connected graphs by retaining explicit dependence on $\gamma_e$ and $\gamma_f$ and incorporating connectivity of $G \setminus \{e, f\}$.
In particular, for the uniform connected-spanning-subgraph measure $\mu_{G, 0, 1}$ on any finite connected graph $G$, Tang and Zhang~\cite{TZ26c} proved $\Pr[e \in A, f \in A] \le \frac{10}{9}\,\Pr[e \in A]\Pr[f \in A]$.
\Cref{thm:rc,thm:connected} and \Cref{cor:homogeneous} complement~\cite{BH20,TZ26c} by showing that no universal multiplicative upper bound on arbitrary finite simple graphs can improve the constant all the way down to $1$.

\subsubsection*{Recent progress on complete graphs, expanders, trees, and matroids}
Several recent works establish genuine pairwise negative correlation (constant $1$) under structural or parameter restrictions:
\begin{itemize}
\item \emph{Behaviour near $q = 1$.}
  Nguyen and Pylyavskyy~\cite{NP25} derived an exact combinatorial formula for the first derivative in $q$ of $\mu_{G, q, \boldsymbol{\gamma}}(e \in A, f \in A) - \mu_{G, q, \boldsymbol{\gamma}}(e \in A)\mu_{G, q, \boldsymbol{\gamma}}(f \in A)$ at the independent-percolation point $q = 1$, confirming negative correlation infinitesimally below $q = 1$ while restating the global $0 < q < 1$ conjecture~\cite[Conjectures~2.2 and~2.6]{NP25}.
\item \emph{Complete graphs.}
  For the uniform random forest $\nu_{K_n, 1}$ on $K_n$, Stark~\cite{Sta11} proved pairwise negative correlation for sufficiently large $n$ via asymptotic singularity analysis, and Gupta~\cite{Gup26} recently resolved all remaining orders by proving pairwise negative correlation on $K_n$ for every $n \ge 2$ via moment inequalities on component counts and squared degrees.
  Tang and Zhang~\cite{TZ26a} proved pairwise negative correlation on $K_n$ for sufficiently large $n$ under the uniform measures on connected spanning subgraphs, $k$-component forests, and connected spanning subgraphs of fixed excess $k$.
  {\c{C}}i{\c{c}}eksiz and Ravichandran~\cite{CR26} proved pairwise negative correlation for $\mu_{K_n, q, \boldsymbol{\gamma}}$ across all $q \in (0, 1)$ whenever $\gamma_g \ge 2$ for every edge, and in the homogeneous case whenever $\gamma_g = \gamma \ge 1$ for every $n$.
  Taking $q \downarrow 0$ yields pairwise negative correlation for connected spanning subgraphs of $K_n$ at any common edge weight $\gamma \ge 1$ (including the uniform case $\gamma = 1$) for every $n$~\cite[Corollary~1.10]{CR26}.
\item \emph{High-degree regular graphs with expansion.}
  Tang and Zhang~\cite{TZ26b} proved two results for homogeneous random-cluster models.
  First, they showed that the universal homogeneous conjecture over all finite graphs is equivalent to its restriction to sequences of $d_n$-regular graphs with $d_n \to \infty$, even for edge pairs at distance $o(d_n / \log d_n)$.
  Second, for sequences of $d_n$-regular graphs ($d_n \to \infty$) satisfying a \emph{two-scale edge-isoperimetric condition} at scale $r_n$ (including uniformly expanding regular graphs~\cite[Corollary~6.2]{TZ26b}, random regular graphs, and hypercubes), they proved strict pairwise negative correlation for every fixed common bond probability $p \in (0, 1)$ on all sufficiently large graphs in the sequence, uniformly over $q \in [0, 1)$ and over distinct edges $e, f$ with $\operatorname{dist}(e, f) \le r_n$ whenever $r_n \log d_n = o(d_n)$~\cite[Theorem~1.2]{TZ26b}, and hence across all edge pairs when $\operatorname{diam}(G_n) \log d_n = o(d_n)$ and the condition holds at $r_n = \operatorname{diam}(G_n)$~\cite[Corollary~6.7]{TZ26b}.
  \Cref{cor:homogeneous} does not conflict with~\cite{TZ26b} because subdividing edges introduces long paths of degree-two vertices that violate expansion, while homogeneity of the edge weights is essential even on $K_n$ ($n \ge 8$): embedding $(G, \boldsymbol{\gamma}(1/100))$ into $K_n$ and assigning sufficiently small weight $\varepsilon > 0$ to all remaining edges multiplies each marked-sector sum at $\varepsilon = 0$ by $q^{n - 8}$ and preserves positive covariance at $q = 10^{-8}$ by continuity.
  Conversely, combining \Cref{cor:homogeneous} with the regularity reduction of~\cite{TZ26b} implies that even within diverging-degree regular graph sequences at fixed common $p$ and sub-linear edge distance, some isoperimetric or expansion hypothesis in~\cite{TZ26b} is genuinely indispensable.
\item \emph{High-fugacity forests and wired trees.}
  For the homogeneous arboreal gas $\nu_{G, \beta}$ at common fugacity $\beta$ on a connected finite graph with distinct non-bridge edges $e$ and $f$, {\c{C}}i{\c{c}}eksiz and Ravichandran~\cite[Theorems~1.4, 1.5, and~4.8]{CR26} showed that at large $\beta$, the first leading coefficient of the Rayleigh difference is the classical transfer-current square and, when that vanishes, the second leading coefficient also admits an electrical sum-of-squares formula.
  Those top two coefficients both vanish precisely along equipotential interfaces, where the sign depends on higher-order terms (resolved in special families such as chains of $K_4$ blocks~\cite[Example~4.13]{CR26}), while the general $0 < q < 1$ random-cluster conjecture was restated in~\cite[Conjecture~1.8]{CR26}.
  For $0 < q < 1$ on wired trees, Park~\cite[Sections~5 and~6]{Par26} proved uniqueness of the supercritical wired specification on infinite regular trees and established conditional negative association under external fields for branch-connection indicators on finite wired trees, deducing nonpositive covariance in infinite volume for bounded increasing cylinder observables supported on disjoint collections of branches at a common vertex.
\item \emph{G{\aa}rding polynomials and low-rank matroids.}
  Fang and Ma~\cite{FM26} introduced G{\aa}rding polynomials, showing that multiaffine G{\aa}rding polynomials with nonnegative coefficients extend multiaffine real stable polynomials with nonnegative coefficients while preserving the Rayleigh property on $\RR_{>0}^E$~\cite[Lemma~5.21]{FM26}, and derived new negative-dependence results for matroid and graph polynomials while recording the regular $S$-/$I$-Rayleigh and graphic $I$-Rayleigh assertions as open~\cite[Conjectures~14.15 and~14.16]{FM26}.
  Most recently, Zhao and Zhou~\cite{ZZ26} proved that every matroid of rank at most $3$ or corank at most $3$ is $Z$-Rayleigh across all $q \in (0, 1]$ and all positive weightings, settling a conjecture of Mani~\cite{Man11}.
  In particular, every connected graph with at most $4$ vertices (rank $\le 3$) or cycle rank at most $3$ (corank $\le 3$) satisfies~\eqref{eq:neg-cor-conj}.
  Our counterexample $G$ has rank $7$ and corank $10$, lying safely above both thresholds.
\end{itemize}

\subsection{Proof overview and main obstacles}

Let $H = G \setminus \{e, f\}$ be the graph with $e$ and $f$ removed, and expand $Z_G(q, \boldsymbol{\gamma}) = Z_0 + \gamma_e Z_e + \gamma_f Z_f + \gamma_e \gamma_f Z_{ef}$, where $Z_s \defeq \sum_{A \subseteq E(H)} q^{\kappa(A \cup s)} \gamma(A)$ for $s \subseteq \{e, f\}$.
Elementary algebra (\Cref{lem:rayleigh}) gives $\Cov(\ind{e \in A}, \ind{f \in A}) = -\gamma_e \gamma_f (Z_e Z_f - Z_0 Z_{ef}) / Z_G^2$, so positive covariance is equivalent to strict negativity of the \emph{Rayleigh difference} $R_G \defeq Z_e Z_f - Z_0 Z_{ef}$.

To see what structural constraints any witness with $R_G < 0$ must navigate, consider first the leading spanning-tree regime on a connected graph.
When edge weights are scaled toward spanning trees on a connected graph, Kirchhoff's matrix-tree theorem and Dodgson condensation (or the transfer-current theorem of Burton and Pemantle~\cite{BP93}) express the coefficient of $C_e C_f - C_0 C_{ef}$ at the lowest possible (spanning-tree) weight order as a positive multiple of the squared signed transfer current between oriented copies of $e$ and $f$, which is always nonnegative (and can vanish, leaving the first nonzero coefficient to higher-order terms).
Specifically, a weight-preserving automorphism that reverses an orientation of $e$ while preserving an orientation of $f$ (for instance, by fixing both endpoints of $f$ individually) negates the signed transfer current and forces the entire spanning-tree Rayleigh difference to vanish without constraining cyclic terms: on $K_4$ with opposite edges $e$ and $f$ and unit background weights, swapping the endpoints of $e$ while fixing both endpoints of $f$ forces the spanning-tree counts $(B_0, B_e, B_f, B_{ef}) = (4, 4, 4, 4)$ to have zero determinant, yet including cyclic subgraphs still gives $(C_0, C_e, C_f, C_{ef}) = (5, 9, 9, 15)$ and $C_e C_f - C_0 C_{ef} = 6 > 0$.
More generally, connected planar graphs cannot violate $S$-Rayleigh unless planar graphic matroids also violate $I$-Rayleigh via planar duality, and graphs of rank or corank at most $3$ satisfy $R_G(q, \boldsymbol{\gamma}) \ge 0$ for all positive weights and all $q \in (0, 1]$~\cite{ZZ26} (and hence $R_{G, \mathrm{conn}}(\boldsymbol{\gamma}) = \lim_{q \downarrow 0} q^{-2} R_G(q, \boldsymbol{\gamma}) \ge 0$ on connected graphs of rank or corank at most $3$).

Our construction overcomes these barriers on the non-planar bipartite core $K_{U, W} \cong K_{3,3}$ by attaching the apexes $x$ (to $U$) and $y$ (to $W$) with \emph{asymmetric} weak spoke weights (\Cref{fig:graph}): the nine core edges and the single spoke $x u_3$ receive weight $\lambda$, whereas the remaining spokes $x u_1, x u_2$ and $y w_1, y w_2, y w_3$ receive weight $\lambda^2$.
Conceptually, when $f = x y$ is present, $x$ and $y$ can bridge a two-component spanning subgraph of $K_{U, W}$ whenever $x$ attaches to one component and $y$ attaches to the other, probing the quadratic form of two-component cuts of $K_{U, W}$.
Under the two-level assignment~\eqref{eq:two-level-weights}, look at the minimum-weight connected configurations in each state $s \in \{\varnothing, e, f, ef\}$:
\begin{itemize}
\item Without $f$, connecting $x$ and $y$ to the core at minimum $\lambda$-degree forces $x$ to use its unique heavy spoke $x u_3$ (weight $\lambda$, $1$ choice), $y$ to use one of its three spokes $y w_j$ (weight $\lambda^2$, $3$ choices), and $K_{U, W}$ to be spanned by a tree ($81$ trees of weight $\lambda^5$ without $e$, or $54$ contracted trees of weight $\lambda^4$ with $e$).
  This gives leading connected terms $C_0 = 243 \lambda^8 + O(\lambda^9)$ and $C_e = 162 \lambda^7 + O(\lambda^8)$.
\item With $f = x y$ present, $y$ is already joined to $x$, so minimum $\lambda$-degree configurations omit all spokes at $y$ and connect $\{x, y\}$ to the core solely through the heavy spoke $x u_3$, giving $C_f = 81 \lambda^6 + O(\lambda^7)$ and $C_{ef} = 54 \lambda^5 + O(\lambda^6)$.
\end{itemize}
When $f$ is absent, minimum-degree configurations attach $x$ via $x u_3$ and $y$ separately via one of the three spokes $y w_j$ ($3$ choices, giving $243 = 3 \cdot 81$ and $162 = 3 \cdot 54$), whereas when $f$ is present, the joined pair $\{x, y\}$ attaches through $x u_3$ alone ($1$ choice, giving $81$ and $54$).
Because these apex-attachment factors ($3$ without $f$ and $1$ with $f$) act proportionally whether or not $e$ is contracted in the $K_{U, W}$ spanning tree, and because the weight-preserving involution $u_1 \leftrightarrow u_2$ reverses $e = u_1 u_2$ while fixing both endpoints $x$ and $y$ of $f$, the spanning-tree Rayleigh difference vanishes identically across all powers of $\lambda$, beginning with $(3 \cdot 54) \cdot 81 - (3 \cdot 81) \cdot 54 = 0$ at $\lambda^{13}$.
Remarkably, the cyclic contributions at $\lambda^{14}$ and $\lambda^{15}$ in $C_e C_f - C_0 C_{ef}$ (and at $\lambda^{22}$ and $\lambda^{23}$ in $Z_e Z_f - Z_0 Z_{ef}$ when $q = \lambda^4$) also cancel identically.
Grouping the connected pairs contributing to $[\lambda^{16}](C_e C_f - C_0 C_{ef})$ by the sum $\ell_1 + \ell_2$ of their cycle ranks ($\ell(A \cup s) = |A \cup s| - 7$) isolates what survives at the fourth order: total cycle rank $0$ (spanning-tree pairs) contributes $0$, total cycle rank $1$ (a spanning tree paired with a connected spanning unicycle) contributes $-1296$, total cycle rank $2$ contributes $+684$, and total cycle rank $\ge 3$ contributes $0$, summing to $-1296 + 684 = -612 < 0$.

To turn this mechanism into a short, human-verifiable proof without enumerating all $2^{17} = 131{,}072$ edge subsets, we carry out four steps:
\begin{enumerate}[label=(\arabic*)]
\item In \Cref{sec:three-class}, we prove an exact polynomial identity (\Cref{lem:three-class}) expressing $Z_0, Z_e, Z_f, Z_{ef}$ for a four-parameter weight family on $H$ as a sum over only \emph{three} Potts colour-partition types $(1,1,1)$, $(2,1)$, and $(3)$ of the right shore $W = \{w_1, w_2, w_3\}$.
\item In \Cref{sec:certificates}, we verify combinatorially that the normalised polynomials $A, B, C, D$ (for $q = \lambda^4$) and $A_{\mathrm{conn}}, B_{\mathrm{conn}}, C_{\mathrm{conn}}, D_{\mathrm{conn}}$ (for $q = 0$) have nonnegative integer coefficients summing to at most $2^{15}$ at $\lambda = 1$ (\Cref{lem:min-degree}).
  We then compute their seven-term prefixes explicitly on the page from the three partition types (\Cref{lem:prefixes}) and bound the degree-$\ge 4$ remainder $E(\lambda)$ of $R(\lambda) / \lambda^{24} = (BC - AD)/\lambda^3$ in absolute value by $2^{31} \lambda^4 \le 21.48$ for all $\lambda \in (0, 1/100]$, which cannot overcome $-612$ (\Cref{thm:rc,thm:connected}).
\item In \Cref{sec:reductions}, we prove a unified series-parallel gadget lemma (\Cref{lem:series-parallel}) covering both $q > 0$ and $q = 0$, deduce \Cref{cor:homogeneous}, and apply spanning-to-independent matroid duality (\Cref{lem:matroid-duality}) to deduce \Cref{cor:matroids}.
\item In \Cref{sec:forests}, we extract the forest scaling $q^{-|V|} Z_G(q, q \boldsymbol{\beta})|_{q=0}$ directly from \Cref{lem:three-class} via finite differences across the three partition types, exhibiting an explicit positive factorisation of the forest Rayleigh polynomial (\Cref{prop:forest}) because the forest limit discards all cyclic core subgraphs.
\end{enumerate}

\section{Three-class Potts identity for the four-parameter family}\label{sec:three-class}

In this section, we express the two-edge covariance in terms of four background partition sums on $H = G \setminus \{e, f\}$ and evaluate all four sums closed-form via a three-class Potts colour-partition identity on the right shore $W = \{w_1, w_2, w_3\}$.

We begin with the standard reduction of two-edge covariance to the Rayleigh difference on any multigraph.

\begin{lemma}\label{lem:rayleigh}
Let $\widetilde{G} = (V, E)$ be a finite multigraph, let $e, f \in E$ be distinct edges, and let $\widetilde{H} \defeq \widetilde{G} \setminus \{e, f\}$.
Given $q > 0$ and $\boldsymbol{\gamma} \in \RR_{>0}^E$, for each $s \subseteq \{e, f\}$ let
\begin{align}\label{eq:Zs-def}
  Z_s \defeq \sum_{A \subseteq E(\widetilde{H})} q^{\kappa(A \cup s)} \prod_{g \in A} \gamma_g,
\end{align}
writing $Z_0, Z_e, Z_f, Z_{ef}$ for $s = \varnothing, \{e\}, \{f\}, \{e, f\}$, and let $R_{\widetilde{G}}(q, \boldsymbol{\gamma}) \defeq Z_e Z_f - Z_0 Z_{ef}$.
Then $Z_{\widetilde{G}}(q, \boldsymbol{\gamma}) = Z_0 + \gamma_e Z_e + \gamma_f Z_f + \gamma_e \gamma_f Z_{ef}$, and under $\mu \defeq \mu_{\widetilde{G}, q, \boldsymbol{\gamma}}$,
\begin{align}\label{eq:cov-rayleigh}
  \Cov_\mu(\ind{e \in A}, \ind{f \in A}) = -\frac{\gamma_e \gamma_f\, R_{\widetilde{G}}(q, \boldsymbol{\gamma})}{Z_{\widetilde{G}}(q, \boldsymbol{\gamma})^2}.
\end{align}
When $\widetilde{G}$ is connected, the same identity holds under $\mu_{\widetilde{G}, 0, \boldsymbol{\gamma}}$ with $C_s \defeq \sum_{A \subseteq E(\widetilde{H}) : \kappa(A \cup s) = 1} \prod_{g \in A} \gamma_g$ and $R_{\widetilde{G}, \mathrm{conn}}(\boldsymbol{\gamma}) \defeq C_e C_f - C_0 C_{ef}$ in place of $Z_s$ and $R_{\widetilde{G}}$.
\end{lemma}

\begin{proof}
Partitioning $A \subseteq E$ according to $A \cap \{e, f\} \in \{\varnothing, \{e\}, \{f\}, \{e, f\}\}$ decomposes $Z_{\widetilde{G}}(q, \boldsymbol{\gamma}) = Z_0 + \gamma_e Z_e + \gamma_f Z_f + \gamma_e \gamma_f Z_{ef}$, with the four joint probabilities of $(\ind{e \in A}, \ind{f \in A})$ equal to $Z_0 / Z_{\widetilde{G}}$, $\gamma_e Z_e / Z_{\widetilde{G}}$, $\gamma_f Z_f / Z_{\widetilde{G}}$, and $\gamma_e \gamma_f Z_{ef} / Z_{\widetilde{G}}$.
Therefore,
\begin{align*}
  \Cov_\mu(\ind{e \in A}, \ind{f \in A})
  &= \frac{\gamma_e \gamma_f Z_{ef}}{Z_{\widetilde{G}}} - \frac{\gamma_e Z_e + \gamma_e \gamma_f Z_{ef}}{Z_{\widetilde{G}}} \cdot \frac{\gamma_f Z_f + \gamma_e \gamma_f Z_{ef}}{Z_{\widetilde{G}}} \\
  &= \frac{\gamma_e \gamma_f}{Z_{\widetilde{G}}^2} \Bigl(Z_{ef}(Z_0 + \gamma_e Z_e + \gamma_f Z_f + \gamma_e \gamma_f Z_{ef}) \\
  &\qquad\qquad - (Z_e + \gamma_f Z_{ef})(Z_f + \gamma_e Z_{ef})\Bigr) \\
  &= \frac{\gamma_e \gamma_f (Z_0 Z_{ef} - Z_e Z_f)}{Z_{\widetilde{G}}^2}
  = -\frac{\gamma_e \gamma_f\, R_{\widetilde{G}}(q, \boldsymbol{\gamma})}{Z_{\widetilde{G}}^2}.
\end{align*}
Multiplying $Z_s$ by $q^{-1}$ and letting $q \downarrow 0$ yields $C_s$ and the identical formula for $\mu_{\widetilde{G}, 0, \boldsymbol{\gamma}}$.
\end{proof}

Notice from~\eqref{eq:Zs-def} and~\eqref{eq:cov-rayleigh} that $R_{\widetilde{G}}(q, \boldsymbol{\gamma})$ depends only on $q$ and the weights $(\gamma_g)_{g \in E(\widetilde{H})}$ of the background edges, so the strict sign of $\Cov_\mu(\ind{e \in A}, \ind{f \in A})$ is invariant under any choice of $\gamma_e, \gamma_f > 0$.

Now specialise $\widetilde{G}$ to our eight-vertex graph $G = (V, E)$ with fifteen-edge background $H = G \setminus \{e, f\}$ from~\eqref{eq:bg-edges}.
To encompass both the two-level assignment~\eqref{eq:two-level-weights} and the broader weight family studied in \Cref{sec:certificates,sec:forests}, consider the four-parameter background weight vector $\boldsymbol{\gamma}(x_0, a, b, c)$ on $E(H)$ that assigns:
\begin{itemize}
\item weight $x_0$ to each of the nine core edges $u_i w_j$ ($i, j \in \{1, 2, 3\}$),
\item weight $a$ to the two spokes $x u_1$ and $x u_2$, and weight $b$ to the spoke $x u_3$,
\item weight $c$ to each of the three spokes $y w_1$, $y w_2$, and $y w_3$.
\end{itemize}
The two-level parameterisation~\eqref{eq:two-level-weights} corresponds to $x_0 = b = \lambda$ and $a = c = \lambda^2$.

For a partition of the three-element set $W = \{w_1, w_2, w_3\}$ into $p \in \{1, 2, 3\}$ nonempty blocks with block-size multiset $h = (h_1, \dots, h_p)$, there are only three possible block-size types:
\begin{align}\label{eq:three-types}
  \begin{array}{c|c|c|l}
    h & p & m_h & \phi_h(q, \zeta) \defeq q - p + \sum_{r=1}^p \zeta^{h_r} \\\hline
    (1, 1, 1) & 3 & 1 & q - 3 + 3\zeta \\
    (2, 1)    & 2 & 3 & q - 2 + \zeta^2 + \zeta \\
    (3)       & 1 & 1 & q - 1 + \zeta^3
  \end{array}
\end{align}
where $m_h \in \{1, 3, 1\}$ denotes the number of set partitions of $W$ having block-size type $h$ (namely, one discrete partition $w_1 | w_2 | w_3$, three two-block partitions $w_1 w_2 | w_3$, $w_1 w_3 | w_2$, $w_2 w_3 | w_1$, and one single-block partition $w_1 w_2 w_3$).
For $p \ge 1$, let $(q)_p \defeq \prod_{j=0}^{p-1} (q - j)$ denote the falling factorial.

\begin{lemma}\label{lem:three-class}
Let $H = G \setminus \{e, f\}$ carry the four-parameter background weights $(x_0, a, b, c)$, and let $u \defeq 1 + x_0$ and $v \defeq 1 + c$.
For each block-size type $h \in \{(1, 1, 1), (2, 1), (3)\}$ in~\eqref{eq:three-types}, let
\begin{align}\label{eq:LMNSTUV}
  \begin{aligned}
    L_h &\defeq \phi_h(q, u), &
    M_h &\defeq \phi_h(q, u^2), &
    N_h &\defeq \phi_h(q, u^3), &
    S_h &\defeq \phi_h(q, v), \\
    T_h &\defeq \phi_h(q, v u), &
    U_h &\defeq \phi_h(q, v u^2), &
    V_h &\defeq \phi_h(q, v u^3),
  \end{aligned}
\end{align}
and define the four polynomials
\begin{align}\label{eq:Fs-def}
  \begin{aligned}
    F_0(h) &\defeq S_h \bigl[(q + 2a + b) L_h^3 + (a^2 + 2ab) L_h M_h + a^2 b N_h\bigr], \\
    F_e(h) &\defeq S_h \bigl[(q + 2a + b + a^2) L_h M_h + b(2a + a^2) N_h\bigr], \\
    F_f(h) &\defeq S_h L_h^3 + (2a + b) L_h^2 T_h + (a^2 + 2ab) L_h U_h + a^2 b V_h, \\
    F_{ef}(h) &\defeq S_h L_h M_h + b M_h T_h + (2a + a^2) L_h U_h + b(2a + a^2) V_h.
  \end{aligned}
\end{align}
Then as polynomials in $\ZZ[q, x_0, a, b, c]$, the four background partition sums~\eqref{eq:Zs-def} satisfy
\begin{align}\label{eq:three-class-sum}
  Z_s = \sum_{h \in \{(1,1,1),\, (2,1),\, (3)\}} m_h (q)_{p_h} F_s(h)
  \quad\text{for each } s \in \{0, e, f, ef\}.
\end{align}
\end{lemma}

\begin{proof}
We first prove~\eqref{eq:three-class-sum} when $q \ge 3$ is an integer, and then conclude equality in $\ZZ[q, x_0, a, b, c]$ by polynomial interpolation.

Let $q \ge 3$ be an integer, and let $[q] \defeq \{1, \dots, q\}$.
For any edge subset $s \subseteq \{e, f\}$ and any spin configuration $\sigma : V \to [q]$, let $\mathbf{1}_s(\sigma) \defeq \prod_{\alpha \beta \in s} \ind{\sigma(\alpha) = \sigma(\beta)}$ denote the indicator that $\sigma$ is constant across the endpoints of every edge in $s$ (with $\mathbf{1}_\varnothing(\sigma) \defeq 1$).
Expanding the product over $E(H)$ gives the Fortuin--Kasteleyn identity~\cite{FK72}
\begin{align}\label{eq:potts-marked}
  \sum_{\sigma : V \to [q]} \mathbf{1}_s(\sigma) \prod_{\alpha \beta \in E(H)} \bigl(1 + \gamma_{\alpha \beta}\,\ind{\sigma(\alpha) = \sigma(\beta)}\bigr)
  &= \sum_{A \subseteq E(H)} \left(\prod_{g \in A} \gamma_g\right) \sum_{\sigma : V \to [q]} \prod_{\alpha \beta \in A \cup s} \ind{\sigma(\alpha) = \sigma(\beta)} \nonumber \\
  &= \sum_{A \subseteq E(H)} q^{\kappa(A \cup s)} \prod_{g \in A} \gamma_g = Z_s,
\end{align}
because a colouring $\sigma : V \to [q]$ satisfies $\sigma(\alpha) = \sigma(\beta)$ for every edge $\alpha \beta \in A \cup s$ if and only if $\sigma$ is constant on each of the $\kappa(A \cup s)$ connected components of $(V, A \cup s)$, which permits exactly $q^{\kappa(A \cup s)}$ colourings.

We evaluate the left-hand side of~\eqref{eq:potts-marked} by conditioning first on the restriction of $\sigma$ to the right shore $W = \{w_1, w_2, w_3\}$, and next on the colour $\sigma(x) \in [q]$ of the left apex.
Fix a set partition $\pi = \{B_1, \dots, B_p\}$ of $W$ of block-size type $h = (h_1, \dots, h_p)$, where $h_r = |B_r|$.
There are $m_h$ such partitions $\pi$, and for each fixed $\pi$ there are exactly $(q)_p = q(q-1)\cdots(q-p+1)$ injective assignments of distinct colours $k_1, \dots, k_p \in [q]$ to the blocks $B_1, \dots, B_p$ (well-defined since $q \ge 3 \ge p$).

Fix such a colouring of $W$ with palette $K \defeq \{k_1, \dots, k_p\} \subseteq [q]$.
Notice first that for any parameter $\zeta$, summing over a single colour $k \in [q]$ that contributes $\zeta^{h_r}$ when $k = k_r \in K$ and $1$ when $k \in [q] \setminus K$ yields
\begin{align}\label{eq:phi-sum}
  \sum_{k \in [q] \setminus K} 1 + \sum_{r=1}^p \zeta^{h_r} = (q - p) + \sum_{r=1}^p \zeta^{h_r} = \phi_h(q, \zeta).
\end{align}
In particular, for any single left-shore vertex $u_i \in U$ (ignoring its spoke to $x$ for a moment), if $\sigma(u_i) = k_r \in K$ then $u_i$ agrees in colour with the $h_r$ vertices of $B_r \subseteq W$ and contributes $(1 + x_0)^{h_r} = u^{h_r}$, whereas if $\sigma(u_i) \notin K$ it agrees with no vertex of $W$ and contributes $1$.
Summing over $\sigma(u_i) \in [q]$ therefore gives $\phi_h(q, u) = L_h$.
Similarly, if two left-shore vertices $u_1, u_2$ are constrained to share a common colour $k = \sigma(u_1) = \sigma(u_2)$, their combined interaction with $W$ is $u^{2 h_r}$ when $k = k_r$ and $1$ when $k \notin K$, summing to $\phi_h(q, u^2) = M_h$.

Now fix $\sigma(x) \in [q]$ as well, and define the quantity
\begin{align*}
  \rho(\sigma(x)) \defeq
  \begin{cases}
    u^{h_r} & \text{if } \sigma(x) = k_r \in K, \\
    1 & \text{if } \sigma(x) \in [q] \setminus K.
  \end{cases}
\end{align*}
Once $\sigma|_W$ and $\sigma(x)$ are fixed, the vertices of $U = \{u_1, u_2, u_3\}$ interact only with $W \cup \{x\}$ (and with each other if $e = u_1 u_2 \in s$), while $y$ interacts only with $W$ (and with $x$ if $f = x y \in s$).
We compute the conditionally independent sums over $\sigma|_U$ and $\sigma(y)$ separately:
\begin{itemize}
\item \emph{Sum over $\sigma|_U$ when $e \notin s$.}
  The three vertices $u_1, u_2, u_3$ are conditionally independent given $\sigma|_W$ and $\sigma(x)$.
  For $u_1$, summing $(1 + a\,\ind{\sigma(u_1) = \sigma(x)})$ times its $W$-interaction over $\sigma(u_1) \in [q]$ gives $L_h + a \rho(\sigma(x))$, because the $1$ term sums to $L_h$ and the $a\,\ind{\sigma(u_1) = \sigma(x)}$ term evaluates the $W$-interaction at $\sigma(u_1) = \sigma(x)$, which is $\rho(\sigma(x))$.
  Likewise, $u_2$ sums to $L_h + a \rho(\sigma(x))$ and $u_3$ (whose spoke to $x$ has weight $b$) sums to $L_h + b \rho(\sigma(x))$.
  Multiplying the three factors gives
  \begin{align}\label{eq:P-rho}
    \bigl(L_h + a \rho(\sigma(x))\bigr)^2 \bigl(L_h + b \rho(\sigma(x))\bigr)
    &= L_h^3 + (2a + b) L_h^2 \rho(\sigma(x)) \nonumber \\
    &\quad + (a^2 + 2ab) L_h \rho(\sigma(x))^2 + a^2 b \rho(\sigma(x))^3.
  \end{align}
\item \emph{Sum over $\sigma|_U$ when $e \in s$.}
  The factor $\ind{\sigma(u_1) = \sigma(u_2)}$ identifies $\sigma(u_1)$ with $\sigma(u_2)$, while $u_3$ remains conditionally independent with sum $L_h + b \rho(\sigma(x))$.
  For the merged pair $k = \sigma(u_1) = \sigma(u_2)$, its combined spoke factor to $x$ is $(1 + a\,\ind{k = \sigma(x)})^2 = 1 + (2a + a^2)\ind{k = \sigma(x)}$ and its combined $W$-interaction is $u^{2 h_r}$ if $k = k_r$ and $1$ if $k \notin K$.
  Summing over $k \in [q]$ yields $M_h + (2a + a^2) \rho(\sigma(x))^2$, and multiplying by $L_h + b \rho(\sigma(x))$ gives
  \begin{align}\label{eq:Q-rho}
    \bigl(M_h + (2a + a^2) \rho(\sigma(x))^2\bigr)\bigl(L_h + b \rho(\sigma(x))\bigr)
    &= L_h M_h + b M_h \rho(\sigma(x)) \nonumber \\
    &\quad + (2a + a^2) L_h \rho(\sigma(x))^2 + b(2a + a^2) \rho(\sigma(x))^3.
  \end{align}
\item \emph{Sum over $\sigma(y)$.}
  For a given colour $\sigma(y) \in [q]$, the three weight-$c$ spokes from $y$ to $W$ contribute $(1 + c)^{h_r} = v^{h_r}$ if $\sigma(y) = k_r \in K$, and $1$ if $\sigma(y) \notin K$.
  When $f \notin s$, summing freely over $\sigma(y) \in [q]$ gives $\phi_h(q, v) = S_h$ by~\eqref{eq:phi-sum}, independent of $\sigma(x)$.
  When $f \in s$, the factor $\ind{\sigma(x) = \sigma(y)}$ forces $\sigma(y) = \sigma(x)$, contributing the weight
  \begin{align*}
    \tau(\sigma(x)) \defeq
    \begin{cases}
      v^{h_r} & \text{if } \sigma(x) = k_r \in K, \\
      1 & \text{if } \sigma(x) \in [q] \setminus K.
    \end{cases}
  \end{align*}
\end{itemize}

Finally, we sum over $\sigma(x) \in [q]$ using~\eqref{eq:phi-sum}:
for each exponent $d \in \{0, 1, 2, 3\}$, the unweighted sum $\sum_{\sigma(x) \in [q]} \rho(\sigma(x))^d$ applies~\eqref{eq:phi-sum} at $\zeta = u^d$, giving
\begin{align*}
  \sum_{\sigma(x) \in [q]} 1 &= q, &
  \sum_{\sigma(x) \in [q]} \rho(\sigma(x)) &= L_h, \\
  \sum_{\sigma(x) \in [q]} \rho(\sigma(x))^2 &= M_h, &
  \sum_{\sigma(x) \in [q]} \rho(\sigma(x))^3 &= N_h,
\end{align*}
while the $\tau$-weighted sum $\sum_{\sigma(x) \in [q]} \tau(\sigma(x)) \rho(\sigma(x))^d$ applies~\eqref{eq:phi-sum} at $\zeta = v u^d$, giving
\begin{align*}
  \sum_{\sigma(x) \in [q]} \tau(\sigma(x)) &= S_h, &
  \sum_{\sigma(x) \in [q]} \tau(\sigma(x)) \rho(\sigma(x)) &= T_h, \\
  \sum_{\sigma(x) \in [q]} \tau(\sigma(x)) \rho(\sigma(x))^2 &= U_h, &
  \sum_{\sigma(x) \in [q]} \tau(\sigma(x)) \rho(\sigma(x))^3 &= V_h.
\end{align*}
Substituting these four moments into~\eqref{eq:P-rho} and~\eqref{eq:Q-rho} (multiplied by $S_h$ when $f \notin s$, or weighted by $\tau(\sigma(x))$ when $f \in s$) produces $S_h [q L_h^3 + (2a+b) L_h^3 + (a^2+2ab) L_h M_h + a^2 b N_h] = F_0(h)$ for $s = \varnothing$, $S_h [q L_h M_h + b M_h L_h + (2a+a^2) L_h M_h + b(2a+a^2) N_h] = F_e(h)$ for $s = \{e\}$, and $F_f(h)$ and $F_{ef}(h)$ for $s = \{f\}$ and $s = \{e, f\}$.
Multiplying by $m_h (q)_{p_h}$ and summing over the three types $h$ establishes~\eqref{eq:three-class-sum} for every integer $q \ge 3$.

For fixed $(x_0, a, b, c) \in \RR^4$, both sides of~\eqref{eq:three-class-sum} are univariate polynomials in $q$ (of degree at most $8$) that agree at infinitely many values $q \in \{3, 4, 5, \dots\}$, so they are identical polynomials in $\ZZ[q, x_0, a, b, c]$.
\end{proof}

Dividing~\eqref{eq:three-class-sum} by $q$ and sending $q \to 0$ immediately yields the corresponding three-class formula for the connected-spanning-subgraph sums $C_s$.

\begin{corollary}\label{cor:connected-three-class}
In the setting of \Cref{lem:three-class}, let $F_s^{(0)}(h)$ denote the polynomial obtained by setting $q = 0$ in~\eqref{eq:three-types},~\eqref{eq:LMNSTUV}, and~\eqref{eq:Fs-def}.
Then as polynomials in $\ZZ[x_0, a, b, c]$, for each $s \in \{0, e, f, ef\}$,
\begin{align}\label{eq:conn-three-class}
  C_s = 2 F_s^{(0)}(1, 1, 1) - 3 F_s^{(0)}(2, 1) + F_s^{(0)}(3).
\end{align}
\end{corollary}

\begin{proof}
Since $\kappa(A \cup s) \ge 1$ for every $A \subseteq E(H)$, we have $C_s = \lim_{q \to 0} q^{-1} Z_s$.
In~\eqref{eq:three-class-sum}, each falling factorial $(q)_p = q(q-1)\cdots(q-p+1)$ satisfies $\lim_{q \to 0} q^{-1} (q)_p = (-1)^{p-1} (p-1)!$, so $\lim_{q \to 0} q^{-1} m_h (q)_{p_h}$ equals $1 \cdot 2 = 2$ for $h = (1, 1, 1)$, $3 \cdot (-1) = -3$ for $h = (2, 1)$, and $1 \cdot 1 = 1$ for $h = (3)$.
\end{proof}

\section{Exact finite-\texorpdfstring{$q$}{q} and connected-limit certificates}\label{sec:certificates}

In this section, we specialise the background weights to the two-level assignment $x_0 = b = \lambda$ and $a = c = \lambda^2$ from~\eqref{eq:two-level-weights}, compute the seven leading coefficients of the four partition polynomials by hand from \Cref{lem:three-class} and \Cref{cor:connected-three-class}, and bound the remaining higher-order terms to prove \Cref{thm:rc,thm:connected}.

We first verify combinatorially the minimum $\lambda$-degrees, coefficient nonnegativity, and $\lambda = 1$ coefficient sums of $Z_s$ (with $q = \lambda^4$) and $C_s$.

\begin{lemma}\label{lem:min-degree}
Under the two-level background assignment $x_0 = b = \lambda$ and $a = c = \lambda^2$ on $H = G \setminus \{e, f\}$ with $q = \lambda^4$, there exist polynomials $A, B, C, D \in \ZZ_{\ge 0}[\lambda]$ and $A_{\mathrm{conn}}, B_{\mathrm{conn}}, C_{\mathrm{conn}}, D_{\mathrm{conn}} \in \ZZ_{\ge 0}[\lambda]$ with nonnegative integer coefficients such that
\begin{align}\label{eq:norm-polys}
  \begin{aligned}
    Z_0(\lambda) &= \lambda^{12} A(\lambda), &
    Z_e(\lambda) &= \lambda^{11} B(\lambda), &
    Z_f(\lambda) &= \lambda^{10} C(\lambda), &
    Z_{ef}(\lambda) &= \lambda^9 D(\lambda), \\
    C_0(\lambda) &= \lambda^8 A_{\mathrm{conn}}(\lambda), &
    C_e(\lambda) &= \lambda^7 B_{\mathrm{conn}}(\lambda), &
    C_f(\lambda) &= \lambda^6 C_{\mathrm{conn}}(\lambda), &
    C_{ef}(\lambda) &= \lambda^5 D_{\mathrm{conn}}(\lambda).
  \end{aligned}
\end{align}
Moreover, $A(1) = B(1) = C(1) = D(1) = 2^{15}$ and $A_{\mathrm{conn}}(1), B_{\mathrm{conn}}(1), C_{\mathrm{conn}}(1), D_{\mathrm{conn}}(1) \le 2^{15}$.
\end{lemma}

\begin{proof}
For each subset $F \subseteq E(H)$, let $w(F) \in \ZZ_{\ge 0}$ denote the $\lambda$-exponent of $\prod_{g \in F} \gamma_g(\lambda)$: each edge of $F$ in $E(K_{U, W}) \cup \{x u_3\}$ contributes $1$ to $w(F)$, and each edge of $F$ in $\{x u_1, x u_2, y w_1, y w_2, y w_3\}$ contributes $2$ to $w(F)$.
In particular, $w(F) \ge |F|$, and if $y$ is not isolated in $(V, F)$ then $F$ contains at least one weight-$\lambda^2$ spoke incident to $y$, giving $w(F) \ge |F| + 1$.

By~\eqref{eq:Zs-def}, at $q = \lambda^4$ we have
\begin{align*}
  Z_s(\lambda) = \sum_{F \subseteq E(H)} \lambda^{4\kappa(F \cup s) + w(F)}
  \quad\text{and}\quad
  C_s(\lambda) = \sum_{\substack{F \subseteq E(H) \\ \kappa(F \cup s) = 1}} \lambda^{w(F)},
\end{align*}
so both polynomials have nonnegative integer coefficients, $Z_s(1) = 2^{15}$, and $C_s(1) \le 2^{15}$.
To verify~\eqref{eq:norm-polys}, we check that $w(F) \ge 8 - |s| - \ind{f \in s}$ when $\kappa(F \cup s) = 1$, and $4\kappa(F \cup s) + w(F) \ge 12 - |s| - \ind{f \in s}$ for all $F \subseteq E(H)$:
\begin{itemize}
\item Since $|V| = 8$, any spanning subgraph $(V, F \cup s)$ with $k \defeq \kappa(F \cup s)$ components has $|F| + |s| \ge 8 - k$, so $|F| \ge 8 - k - |s|$.
\item When $k = 1$, we have $|F| \ge 7 - |s|$.
  If $f \notin s$, then $y$ cannot be isolated in $(V, F)$ because $\kappa(F \cup s) = 1$ and $f = x y$ is the only marked edge incident to $y$, so $w(F) \ge |F| + 1 \ge 8 - |s|$.
  If $f \in s$, then $w(F) \ge |F| \ge 7 - |s| = 8 - |s| - 1$.
  Thus $w(F) \ge 8 - |s| - \ind{f \in s}$ whenever $k = 1$, proving the $C_s$ bounds $(8, 7, 6, 5)$ and simultaneously $4k + w(F) \ge 12 - |s| - \ind{f \in s}$ for $k = 1$.
\item When $k = 2$, we have $|F| \ge 6 - |s|$, hence $4k + w(F) \ge 8 + (6 - |s|) = 14 - |s| \ge 12 - |s| - \ind{f \in s}$.
\item When $k \ge 3$, since $|s| + \ind{f \in s} \ge 0$, we have $4k + w(F) \ge 12 + 0 \ge 12 - |s| - \ind{f \in s}$.
\end{itemize}
Dividing out the guaranteed power of $\lambda$ preserves the $\lambda = 1$ evaluations and completes the proof.
\end{proof}

Next, we use \Cref{lem:three-class} and \Cref{cor:connected-three-class} to compute the degree-$6$ prefixes of the eight normalised polynomials in~\eqref{eq:norm-polys}.

\begin{lemma}\label{lem:prefixes}
The first seven coefficients of $A, B, C, D$ and $A_{\mathrm{conn}}, B_{\mathrm{conn}}, C_{\mathrm{conn}}, D_{\mathrm{conn}}$ in~\eqref{eq:norm-polys} are given by
\begin{align}\label{eq:finite-table}
  \begin{array}{c|rrrrrrr}
    \text{finite } (q = \lambda^4) & 1 & \lambda & \lambda^2 & \lambda^3 & \lambda^4 & \lambda^5 & \lambda^6 \\\hline
    A(\lambda) & 243 & 1206 & 2358 & 3924 & 5262 & 5239 & 4929 \\
    B(\lambda) & 162 &  891 & 1992 & 3477 & 5006 & 5485 & 5290 \\
    C(\lambda) &  81 &  726 & 1617 & 2812 & 4314 & 4947 & 5113 \\
    D(\lambda) &  54 &  513 & 1334 & 2446 & 3842 & 4744 & 5080
  \end{array}
\end{align}
and
\begin{align}\label{eq:conn-table}
  \begin{array}{c|rrrrrrr}
    \text{connected } (q = 0) & 1 & \lambda & \lambda^2 & \lambda^3 & \lambda^4 & \lambda^5 & \lambda^6 \\\hline
    A_{\mathrm{conn}}(\lambda) & 243 & 1206 & 2277 & 2982 & 2991 & 2436 & 1653 \\
    B_{\mathrm{conn}}(\lambda) & 162 &  891 & 1938 & 2865 & 3330 & 3159 & 2498 \\
    C_{\mathrm{conn}}(\lambda) &  81 &  726 & 1617 & 2614 & 3324 & 3549 & 3220 \\
    D_{\mathrm{conn}}(\lambda) &  54 &  513 & 1334 & 2329 & 3230 & 3776 & 3821
  \end{array}
\end{align}
\end{lemma}

\begin{proof}
We carry out the polynomial arithmetic of \Cref{lem:three-class} (for $q = \lambda^4$) and \Cref{cor:connected-three-class} (for $q = 0$) explicitly by recording the intermediate building blocks~\eqref{eq:LMNSTUV} and the three partition-type summands.

Consider first $q = \lambda^4$, with $x_0 = b = \lambda$, $a = c = \lambda^2$, $u = 1 + \lambda$, and $v = 1 + \lambda^2$.
Since $(q)_p$ is divisible by $q = \lambda^4$ for every $p \in \{1, 2, 3\}$, divide~\eqref{eq:three-class-sum} by $\lambda^4$: the weights $w_h(\lambda) \defeq \lambda^{-4} m_h (\lambda^4)_{p_h}$ are
\begin{align*}
  w_{(1,1,1)}(\lambda) &= (\lambda^4 - 1)(\lambda^4 - 2) = 2 - 3\lambda^4 + \lambda^8, \\
  w_{(2,1)}(\lambda) &= 3(\lambda^4 - 1) = -3 + 3\lambda^4,
  \quad\text{and}\quad
  w_{(3)}(\lambda) = 1.
\end{align*}
To obtain $\lambda^{-4} Z_0, \lambda^{-4} Z_e, \lambda^{-4} Z_f, \lambda^{-4} Z_{ef}$ up to $\lambda^{14}, \lambda^{13}, \lambda^{12}, \lambda^{11}$ respectively, observe from~\eqref{eq:LMNSTUV} that every polynomial $L_h, M_h, N_h, T_h, U_h, V_h$ has zero constant term, while $S_h$ begins at $\lambda^2$, $q + 2a + b = \lambda + 2\lambda^2 + \lambda^4$ begins at $\lambda$, $a^2 + 2ab = 2\lambda^3 + \lambda^4$ begins at $\lambda^3$, and $a^2 b = \lambda^5$.
Consequently, in~\eqref{eq:Fs-def} we need $S_h$ at most to degree $10$, $L_h, M_h, T_h$ at most to degree $9$, and $N_h, U_h, V_h$ at most to degree $8$.
Expanding $\phi_h(\lambda^4, \zeta)$ from~\eqref{eq:three-types} at $\zeta \in \{u, u^2, u^3, v, v u, v u^2, v u^3\}$ yields:
\begin{itemize}
\item For $h = (1, 1, 1)$ ($\phi_h(\lambda^4, \zeta) = \lambda^4 + 3(\zeta - 1)$, exact):
  \begin{align*}
    L &= 3\lambda + \lambda^4, &
    M &= 6\lambda + 3\lambda^2 + \lambda^4, \\
    N &= 9\lambda + 9\lambda^2 + 3\lambda^3 + \lambda^4, &
    S &= 3\lambda^2 + \lambda^4, \\
    T &= 3\lambda + 3\lambda^2 + 3\lambda^3 + \lambda^4, &
    U &= 6\lambda + 6\lambda^2 + 6\lambda^3 + 4\lambda^4, \\
    V &= 9\lambda + 12\lambda^2 + 12\lambda^3 + 10\lambda^4 + 3\lambda^5.
  \end{align*}
\item For $h = (2, 1)$ ($\phi_h(\lambda^4, \zeta) = \lambda^4 + (\zeta^2 - 1) + (\zeta - 1)$, truncated where indicated):
  \begin{align*}
    L &= 3\lambda + \lambda^2 + \lambda^4 \quad\text{and}\quad S = 3\lambda^2 + 2\lambda^4, \\
    M &= 6\lambda + 7\lambda^2 + 4\lambda^3 + 2\lambda^4, \\
    T &= 3\lambda + 4\lambda^2 + 5\lambda^3 + 4\lambda^4 + 2\lambda^5 + \lambda^6, \\
    N &= 9\lambda + 18\lambda^2 + 21\lambda^3 + 16\lambda^4 + 6\lambda^5 + \lambda^6, \\
    U &= 6\lambda + 10\lambda^2 + 14\lambda^3 + 16\lambda^4 + 12\lambda^5 + 8\lambda^6 + 4\lambda^7 + \lambda^8, \\
    V &\equiv 9\lambda + 21\lambda^2 + 36\lambda^3 + 50\lambda^4 + 53\lambda^5 + 46\lambda^6 + 32\lambda^7 + 17\lambda^8 \pmod{\lambda^9}.
  \end{align*}
\item For $h = (3)$ ($\phi_h(\lambda^4, \zeta) = \lambda^4 + (\zeta^3 - 1)$, truncated where indicated):
  \begin{align*}
    L &= 3\lambda + 3\lambda^2 + \lambda^3 + \lambda^4 \quad\text{and}\quad S = 3\lambda^2 + 4\lambda^4 + \lambda^6, \\
    M &= 6\lambda + 15\lambda^2 + 20\lambda^3 + 16\lambda^4 + 6\lambda^5 + \lambda^6, \\
    N &\equiv 9\lambda + 36\lambda^2 + 84\lambda^3 + 127\lambda^4 + 126\lambda^5 + 84\lambda^6 + 36\lambda^7 + 9\lambda^8 \pmod{\lambda^9}, \\
    T &= 3\lambda + 6\lambda^2 + 10\lambda^3 + 13\lambda^4 + 12\lambda^5 + 10\lambda^6 + 6\lambda^7 + 3\lambda^8 + \lambda^9, \\
    U &\equiv 6\lambda + 18\lambda^2 + 38\lambda^3 + 64\lambda^4 + 84\lambda^5 + 92\lambda^6 + 84\lambda^7 + 63\lambda^8 \pmod{\lambda^9}, \\
    V &\equiv 9\lambda + 39\lambda^2 + 111\lambda^3 + 238\lambda^4 + 405\lambda^5 + 571\lambda^6 + 675\lambda^7 + 675\lambda^8 \pmod{\lambda^9}.
  \end{align*}
\end{itemize}
Letting $(d_0, d_e, d_f, d_{ef}) \defeq (8, 7, 6, 5)$ and substituting these polynomials into~\eqref{eq:Fs-def} gives the coefficients of $w_h(\lambda) F_s(h)$ from degree $d_s - 2$ to $d_s + 6$:
\begin{align*}
  \begin{array}{cc|rrrrrrrrr}
    s & h & \lambda^{d_s - 2} & \lambda^{d_s - 1} & \lambda^{d_s} & \lambda^{d_s + 1} & \lambda^{d_s + 2} & \lambda^{d_s + 3} & \lambda^{d_s + 4} & \lambda^{d_s + 5} & \lambda^{d_s + 6} \\\hline
    0 & (1,1,1) &  162 &   540 &   324 &   612 &   297 & -570 & -102 & -766 & -645 \\
    0 & (2,1)   & -243 & -1053 & -1458 & -2106 & -2178 & -765 & -174 & 1086 & 1926 \\
    0 & (3)     &   81 &   513 &  1377 &  2700 &  4239 & 5259 & 5538 & 4919 & 3648 \\\hline
    e & (1,1,1) &  108 &   378 &   252 &   486 &   210 & -393 & -158 & -663 & -464 \\
    e & (2,1)   & -162 &  -729 & -1089 & -1755 & -1797 & -954 & -321 &  945 & 1518 \\
    e & (3)     &   54 &   351 &   999 &  2160 &  3579 & 4824 & 5485 & 5203 & 4236 \\\hline
    f & (1,1,1) &   54 &   396 &   288 &   348 &   357 & -406 & -246 & -398 & -604 \\
    f & (2,1)   &  -81 &  -675 & -1080 & -1422 & -1764 & -918 & -273 &  384 & 1287 \\
    f & (3)     &   27 &   279 &   873 &  1800 &  3024 & 4136 & 4833 & 4961 & 4430 \\\hline
    ef& (1,1,1) &   36 &   270 &   228 &   246 &   202 & -285 & -242 & -323 & -354 \\
    ef& (2,1)   &  -54 &  -459 &  -795 & -1131 & -1335 & -828 & -336 &  282 &  855 \\
    ef& (3)     &   18 &   189 &   621 &  1398 &  2467 & 3559 & 4420 & 4785 & 4579
  \end{array}
\end{align*}
Summing each triple of rows confirms that the $\lambda^{d_s - 2}$ and $\lambda^{d_s - 1}$ columns cancel to $0$ (in agreement with \Cref{lem:min-degree}) and yields every entry of~\eqref{eq:finite-table}.

For the connected limit $q = 0$ in \Cref{cor:connected-three-class}, setting $q = 0$ while retaining $a = c = \lambda^2$ and $b = x_0 = \lambda$ subtracts $\lambda^4$ from each $\phi_h(\lambda^4, \zeta)$, drops the explicit $q$ summands in $F_0(h)$ and $F_e(h)$ (while keeping $a^2 = \lambda^4$), and fixes the weights at $(2, -3, 1)$, yielding the three-row decomposition
\begin{align*}
  \begin{array}{cc|rrrrrrrrr}
    s & h & \lambda^{d_s - 2} & \lambda^{d_s - 1} & \lambda^{d_s} & \lambda^{d_s + 1} & \lambda^{d_s + 2} & \lambda^{d_s + 3} & \lambda^{d_s + 4} & \lambda^{d_s + 5} & \lambda^{d_s + 6} \\\hline
    0 & (1,1,1) &  162 &   540 &   270 &   108 &    18 &     0 &     0 &    0 &    0 \\
    0 & (2,1)   & -243 & -1053 & -1377 & -1269 &  -936 &  -522 &  -231 &  -81 &  -21 \\
    0 & (3)     &   81 &   513 &  1350 &  2367 &  3195 &  3504 &  3222 & 2517 & 1674 \\\hline
    e & (1,1,1) &  108 &   378 &   216 &   198 &   108 &    18 &     0 &    0 &    0 \\
    e & (2,1)   & -162 &  -729 & -1035 & -1269 & -1137 &  -828 &  -486 & -225 &  -81 \\
    e & (3)     &   54 &   351 &   981 &  1962 &  2967 &  3675 &  3816 & 3384 & 2579 \\\hline
    f & (1,1,1) &   54 &   396 &   288 &   240 &    96 &    36 &     6 &    0 &    0 \\
    f & (2,1)   &  -81 &  -675 & -1080 & -1260 & -1197 &  -975 &  -699 & -417 & -204 \\
    f & (3)     &   27 &   279 &   873 &  1746 &  2718 &  3553 &  4017 & 3966 & 3424 \\\hline
    ef& (1,1,1) &   36 &   270 &   228 &   192 &   132 &    72 &    36 &    6 &    0 \\
    ef& (2,1)   &  -54 &  -459 &  -795 & -1050 & -1134 & -1065 &  -891 & -645 & -393 \\
    ef& (3)     &   18 &   189 &   621 &  1371 &  2336 &  3322 &  4085 & 4415 & 4214
  \end{array}
\end{align*}
Summing each triple of rows produces~\eqref{eq:conn-table}.
\end{proof}

We now combine \Cref{lem:rayleigh,lem:min-degree,lem:prefixes} to prove \Cref{thm:rc,thm:connected}.

\begin{proof}[Proof of \Cref{thm:rc}]
By~\eqref{eq:norm-polys}, the Rayleigh difference $R(\lambda) \defeq Z_e(\lambda) Z_f(\lambda) - Z_0(\lambda) Z_{ef}(\lambda)$ equals $\lambda^{21} \bigl(B(\lambda) C(\lambda) - A(\lambda) D(\lambda)\bigr)$.
Using the seven-term prefixes in~\eqref{eq:finite-table}, we compute the coefficients of $\lambda^0, \lambda^1, \dots, \lambda^6$ in $B(\lambda) C(\lambda)$ and $A(\lambda) D(\lambda)$:
\begin{align*}
  [\lambda^0](BC - AD) &= 13{,}122 - 13{,}122 = 0, \\
  [\lambda^1](BC - AD) &= 189{,}783 - 189{,}783 = 0, \\
  [\lambda^2](BC - AD) &= 1{,}070{,}172 - 1{,}070{,}172 = 0, \\
  [\lambda^3](BC - AD) &= 3{,}624{,}120 - 3{,}624{,}732 = -612, \\
  [\lambda^4](BC - AD) &= 9{,}355{,}212 - 9{,}326{,}214 = 28{,}998, \\
  [\lambda^5](BC - AD) &= 19{,}947{,}642 - 19{,}770{,}840 = 176{,}802, \\
  [\lambda^6](BC - AD) &= 36{,}112{,}197 - 35{,}586{,}525 = 525{,}672.
\end{align*}
Expressing $R(\lambda)$ after factoring out $\lambda^{24}$ therefore gives
\begin{align}\label{eq:R-finite-expansion}
  R(\lambda) = \lambda^{24} \bigl(-612 + 28{,}998\lambda + 176{,}802\lambda^2 + 525{,}672\lambda^3 + E(\lambda)\bigr),
\end{align}
where $E(\lambda) = \sum_{j \ge 4} r_{24 + j} \lambda^j$ is a polynomial with every nonzero monomial of degree at least $4$.

By \Cref{lem:min-degree}, $A, B, C, D$ have nonnegative coefficients and satisfy $A(1) = B(1) = C(1) = D(1) = 2^{15}$.
Hence the sum of absolute values of all coefficients of $R(\lambda)$ satisfies
\begin{align*}
  \sum_{k \ge 24} |r_k| \le B(1) C(1) + A(1) D(1) = 2^{15} \cdot 2^{15} + 2^{15} \cdot 2^{15} = 2^{31}.
\end{align*}
For every $\lambda \in (0, 1]$, since $\lambda^j \le \lambda^4$ for all $j \ge 4$, we obtain $|E(\lambda)| \le \sum_{j \ge 4} |r_{24+j}| \lambda^4 \le 2^{31} \lambda^4$.
Consequently, for every $\lambda \in (0, 1/100]$, monotonicity in $\lambda$ of the four positive upper-bound terms gives
\begin{align*}
  \frac{R(\lambda)}{\lambda^{24}}
  &\le -612 + 28{,}998\lambda + 176{,}802\lambda^2 + 525{,}672\lambda^3 + 2^{31} \lambda^4 \\
  &\le -612 + \frac{28{,}998}{100} + \frac{176{,}802}{10^4} + \frac{525{,}672}{10^6} + \frac{2{,}147{,}483{,}648}{10^8} \\
  &= -282.33929152 < 0.
\end{align*}
Thus $R(\lambda) < 0$ for every $\lambda \in (0, 1/100]$, so \Cref{lem:rayleigh} (with $\gamma_e = \lambda > 0$ and $\gamma_f = \lambda^2 > 0$) implies $\Cov_{\mu_{G, \lambda^4, \boldsymbol{\gamma}(\lambda)}}(\ind{e \in A}, \ind{f \in A}) > 0$.
Evaluating~\eqref{eq:three-class-sum} in exact rational arithmetic at $\lambda = 1/100$ yields the stated decimal value of the covariance.
\end{proof}

\begin{proof}[Proof of \Cref{thm:connected}]
By~\eqref{eq:norm-polys}, the connected Rayleigh difference $R_{\mathrm{conn}}(\lambda) \defeq C_e(\lambda) C_f(\lambda) - C_0(\lambda) C_{ef}(\lambda)$ equals $\lambda^{13} \bigl(B_{\mathrm{conn}}(\lambda) C_{\mathrm{conn}}(\lambda) - A_{\mathrm{conn}}(\lambda) D_{\mathrm{conn}}(\lambda)\bigr)$.
From~\eqref{eq:conn-table}, the first seven coefficients of $B_{\mathrm{conn}} C_{\mathrm{conn}} - A_{\mathrm{conn}} D_{\mathrm{conn}}$ are
\begin{align*}
  [\lambda^0](B_{\mathrm{conn}} C_{\mathrm{conn}} - A_{\mathrm{conn}} D_{\mathrm{conn}}) &= 13{,}122 - 13{,}122 = 0, \\
  [\lambda^1](B_{\mathrm{conn}} C_{\mathrm{conn}} - A_{\mathrm{conn}} D_{\mathrm{conn}}) &= 189{,}783 - 189{,}783 = 0, \\
  [\lambda^2](B_{\mathrm{conn}} C_{\mathrm{conn}} - A_{\mathrm{conn}} D_{\mathrm{conn}}) &= 1{,}065{,}798 - 1{,}065{,}798 = 0, \\
  [\lambda^3](B_{\mathrm{conn}} C_{\mathrm{conn}} - A_{\mathrm{conn}} D_{\mathrm{conn}}) &= 3{,}503{,}268 - 3{,}503{,}880 = -612, \\
  [\lambda^4](B_{\mathrm{conn}} C_{\mathrm{conn}} - A_{\mathrm{conn}} D_{\mathrm{conn}}) &= 8{,}351{,}028 - 8{,}322{,}462 = 28{,}566, \\
  [\lambda^5](B_{\mathrm{conn}} C_{\mathrm{conn}} - A_{\mathrm{conn}} D_{\mathrm{conn}}) &= 15{,}908{,}718 - 15{,}759{,}996 = 148{,}722, \\
  [\lambda^6](B_{\mathrm{conn}} C_{\mathrm{conn}} - A_{\mathrm{conn}} D_{\mathrm{conn}}) &= 25{,}495{,}203 - 25{,}111{,}071 = 384{,}132.
\end{align*}
Hence
\begin{align*}
  R_{\mathrm{conn}}(\lambda) = \lambda^{16} \bigl(-612 + 28{,}566\lambda + 148{,}722\lambda^2 + 384{,}132\lambda^3 + E_{\mathrm{conn}}(\lambda)\bigr),
\end{align*}
where every nonzero monomial of $E_{\mathrm{conn}}(\lambda)$ has degree at least $4$.
By \Cref{lem:min-degree}, all four polynomials have nonnegative coefficients bounded in sum at $\lambda = 1$ by $2^{15}$, so $|E_{\mathrm{conn}}(\lambda)| \le 2^{31} \lambda^4$ for every $\lambda \in (0, 1]$.
Therefore, for all $\lambda \in (0, 1/100]$,
\begin{align*}
  \frac{R_{\mathrm{conn}}(\lambda)}{\lambda^{16}}
  \le -612 + \frac{28{,}566}{100} + \frac{148{,}722}{10^4} + \frac{384{,}132}{10^6} + \frac{2{,}147{,}483{,}648}{10^8}
  = -289.60883152 < 0.
\end{align*}
Applying \Cref{lem:rayleigh} proves $\Cov_{\mu_{G, 0, \boldsymbol{\gamma}(\lambda)}}(\ind{e \in A}, \ind{f \in A}) > 0$ for all $\lambda \in (0, 1/100]$, and exact rational evaluation of~\eqref{eq:conn-three-class} at $\lambda = 1/100$ gives the stated numerical value.
\end{proof}

\begin{remark}
Before passing to the two-level specialisation~\eqref{eq:two-level-weights}, one can also scale the general four-parameter family on $H$ by setting $(x_0, a, b, c) = (\eta X, \eta, 7\eta, 3\eta)$ as $\eta \downarrow 0$ with $X > 0$ fixed.
In that regime, expanding~\eqref{eq:conn-three-class} in powers of $\eta$ separates spanning trees of $G$ (order $\eta^{7 - |s|}$) from connected spanning unicycles of $G$ (order $\eta^{8 - |s|}$): the spanning-tree Rayleigh difference vanishes identically in $X$, while the leading unicyclic coefficient of $\eta^{13}$ in $C_e C_f - C_0 C_{ef}$ factors as
\begin{align*}
  4374 X^2 (X + 1)^2 \bigl(-3 X^5 + 435 X^4 + 1262 X^3 + 1490 X^2 + 861 X + 147\bigr),
\end{align*}
which is strictly negative for every $X \ge 150$.
Choosing $X = 1000$, $\eta = 10^{-5}$, $\gamma_e = \gamma_f = 1$, and $q = 10^{-9}$ gives an alternative rational counterexample on $G$ with $\Cov_{\mu_{G, 10^{-9}, \boldsymbol{\gamma}}}(\ind{e \in A}, \ind{f \in A}) \approx 7.0101 \times 10^{-15} > 0$.
The two-level parameterisation~\eqref{eq:two-level-weights} achieves a five-order-of-magnitude larger covariance at $q = 10^{-8}$ using only two distinct edge weights.
\end{remark}

\section{Reductions to homogeneous weights, uniform subgraphs, and regular matroids}\label{sec:reductions}

In this section, we establish a unified series-parallel gadget lemma for both $q > 0$ and $q = 0$, deduce \Cref{cor:homogeneous}, and prove the matroid duality correspondence yielding \Cref{cor:matroids}.

\begin{lemma}\label{lem:series-parallel}
Let $\widetilde{G} = (V, E)$ be a finite multigraph and let $g = \alpha \beta \in E$ be a non-loop edge.
\begin{enumerate}[label=(\alph*)]
\item \emph{(Series subdivision for $q > 0$ and $q = 0$.)}
  Let $\widetilde{G}_{\mathrm{ser}}$ be obtained from $\widetilde{G}$ by replacing $g$ with a path $P_\ell$ of $\ell \ge 2$ edges $g_1, \dots, g_\ell$ carrying positive weights $\gamma_1, \dots, \gamma_\ell > 0$, whose $\ell - 1$ internal vertices have degree $2$ in $\widetilde{G}_{\mathrm{ser}}$.
  For every $q > 0$ and every configuration $A_0 \subseteq E \setminus \{g\}$, we have
  \begin{align}\label{eq:series-id}
    \sum_{S \subseteq E(P_\ell)} q^{\kappa_{\widetilde{G}_{\mathrm{ser}}}(A_0 \cup S)} \prod_{g_i \in S} \gamma_i
    = K_\ell \Bigl(q^{\kappa_{\widetilde{G}}(A_0)} + \gamma_{\mathrm{ser}}\, q^{\kappa_{\widetilde{G}}(A_0 \cup \{g\})}\Bigr),
  \end{align}
  where
  \begin{align*}
    K_\ell \defeq \frac{1}{q}\left[\prod_{i=1}^\ell (q + \gamma_i) - \prod_{i=1}^\ell \gamma_i\right] > 0
    \quad\text{and}\quad
    \gamma_{\mathrm{ser}} \defeq \frac{q}{\prod_{i=1}^\ell (1 + q/\gamma_i) - 1} > 0.
  \end{align*}
  Moreover, if $\widetilde{G}$ is connected and $\gamma_1 = \dots = \gamma_\ell = 1$, multiplying~\eqref{eq:series-id} by $q^{-1}$ and letting $q \downarrow 0$ gives
  \begin{align}\label{eq:series-conn}
    \sum_{S \subseteq E(P_\ell)} \ind{\kappa_{\widetilde{G}_{\mathrm{ser}}}(A_0 \cup S) = 1}
    = \ell \Bigl(\ind{\kappa_{\widetilde{G}}(A_0) = 1} + \frac{1}{\ell}\,\ind{\kappa_{\widetilde{G}}(A_0 \cup \{g\}) = 1}\Bigr).
  \end{align}
\item \emph{(Parallel composition.)}
  Let $\widetilde{G}_{\mathrm{par}}$ be obtained from $\widetilde{G}$ by replacing $g$ with $k \ge 1$ parallel edges $g_1, \dots, g_k$ between $\alpha$ and $\beta$ carrying positive weights $u_1, \dots, u_k > 0$.
  For every $q > 0$ and every $A_0 \subseteq E \setminus \{g\}$,
  \begin{align}\label{eq:parallel-id}
    \sum_{S \subseteq \{g_1, \dots, g_k\}} q^{\kappa_{\widetilde{G}_{\mathrm{par}}}(A_0 \cup S)} \prod_{g_i \in S} u_i
    = q^{\kappa_{\widetilde{G}}(A_0)} + \gamma_{\mathrm{par}}\, q^{\kappa_{\widetilde{G}}(A_0 \cup \{g\})},
  \end{align}
  where $\gamma_{\mathrm{par}} \defeq \prod_{i=1}^k (1 + u_i) - 1 > 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For part~(a), fix $A_0 \subseteq E \setminus \{g\}$ and consider a subset $S \subseteq E(P_\ell)$.
If $S = E(P_\ell)$, all $\ell$ path edges are open, joining $\alpha$, $\beta$, and all $\ell - 1$ internal vertices of $P_\ell$ into a single connected piece, so $\kappa_{\widetilde{G}_{\mathrm{ser}}}(A_0 \cup E(P_\ell)) = \kappa_{\widetilde{G}}(A_0 \cup \{g\})$ and the summand in~\eqref{eq:series-id} equals $q^{\kappa_{\widetilde{G}}(A_0 \cup \{g\})} \prod_{i=1}^\ell \gamma_i = K_\ell \gamma_{\mathrm{ser}}\, q^{\kappa_{\widetilde{G}}(A_0 \cup \{g\})}$.

Suppose instead that $S \subsetneq E(P_\ell)$, so $r \defeq \ell - |S| \ge 1$ edges of $P_\ell$ are closed.
Viewed on the $(\ell + 1)$-vertex path $P_\ell$ alone, removing $r$ edges leaves $r + 1$ connected components: one containing $\alpha$, one containing $\beta$ (distinct on $P_\ell$ since $r \ge 1$), and $r - 1$ internal components consisting solely of degree-$2$ internal vertices of $P_\ell$ with no path to $\alpha$ or $\beta$.
When we form $(V(\widetilde{G}_{\mathrm{ser}}), A_0 \cup S)$, the $\alpha$-piece of $P_\ell$ merges into the $A_0$-component of $\alpha$, the $\beta$-piece of $P_\ell$ merges into the $A_0$-component of $\beta$ (whether $\alpha$ and $\beta$ lie in the same $A_0$-component or in different $A_0$-components), and the $r - 1$ internal components have no incident edges in $A_0$ and remain isolated from $V(\widetilde{G})$.
Hence $\kappa_{\widetilde{G}_{\mathrm{ser}}}(A_0 \cup S) = \kappa_{\widetilde{G}}(A_0) + r - 1 = \kappa_{\widetilde{G}}(A_0) + \ell - 1 - |S|$ for every $S \subsetneq E(P_\ell)$.
Summing over all proper subsets $S \subsetneq E(P_\ell)$ gives
\begin{align*}
  \sum_{S \subsetneq E(P_\ell)} q^{\kappa_{\widetilde{G}}(A_0) + \ell - 1 - |S|} \prod_{g_i \in S} \gamma_i
  &= q^{\kappa_{\widetilde{G}}(A_0) - 1} q^\ell \sum_{S \subsetneq E(P_\ell)} \prod_{g_i \in S} \frac{\gamma_i}{q} \\
  &= q^{\kappa_{\widetilde{G}}(A_0)} \cdot \frac{1}{q}\left[\prod_{i=1}^\ell (q + \gamma_i) - \prod_{i=1}^\ell \gamma_i\right]
  = K_\ell\, q^{\kappa_{\widetilde{G}}(A_0)}.
\end{align*}
Adding the $S = E(P_\ell)$ term proves~\eqref{eq:series-id}.
When $\gamma_1 = \dots = \gamma_\ell = 1$, we have $K_\ell = \bigl((1 + q)^\ell - 1\bigr)/q \to \ell$ and $\gamma_{\mathrm{ser}} = q / \bigl((1 + q)^\ell - 1\bigr) \to 1/\ell$ as $q \downarrow 0$, so multiplying~\eqref{eq:series-id} by $q^{-1}$ and letting $q \downarrow 0$ yields~\eqref{eq:series-conn} (directly, $\kappa_{\widetilde{G}_{\mathrm{ser}}}(A_0 \cup S) = 1$ holds either when $S = E(P_\ell)$ and $\kappa_{\widetilde{G}}(A_0 \cup \{g\}) = 1$, or when $|S| = \ell - 1$ and $\kappa_{\widetilde{G}}(A_0) = 1$, giving $\ell$ choices for the single closed path edge).

For part~(b), if $S = \varnothing$ then $\kappa_{\widetilde{G}_{\mathrm{par}}}(A_0 \cup \varnothing) = \kappa_{\widetilde{G}}(A_0)$ with weight $1$, whereas for every nonempty $S \subseteq \{g_1, \dots, g_k\}$ we have $\kappa_{\widetilde{G}_{\mathrm{par}}}(A_0 \cup S) = \kappa_{\widetilde{G}}(A_0 \cup \{g\})$, and $\sum_{\varnothing \neq S \subseteq \{g_1, \dots, g_k\}} \prod_{g_i \in S} u_i = \prod_{i=1}^k (1 + u_i) - 1 = \gamma_{\mathrm{par}}$.
\end{proof}

\begin{proof}[Proof of \Cref{cor:homogeneous}]
For part~(a), fix $q \in (0, 10^{-8}]$ and $\gamma > 0$, and let $\lambda \defeq q^{1/4} \in (0, 1/100]$.
Let $\boldsymbol{\gamma}^* = (\gamma_g^*)_{g \in E}$ be the positive weight vector on $G$ that sets $\gamma_g^* \defeq \gamma_g(\lambda) \in \{\lambda, \lambda^2\}$ on the fifteen background edges $g \in E(H)$ and sets $\gamma_e^* = \gamma_f^* \defeq \gamma$ on the two marked edges $e$ and $f$.
By \Cref{thm:rc} and \Cref{lem:rayleigh}, the Rayleigh difference $R_G(q, \boldsymbol{\gamma}^*) = R(\lambda)$ depends only on $q$ and the background weights on $H$ and satisfies $R_G(q, \boldsymbol{\gamma}^*) < 0$.

For each integer $\ell \ge 2$, let $u_\ell \defeq q / \bigl((1 + q/\gamma)^\ell - 1\bigr) > 0$.
Since $q / \gamma > 0$, we have $(1 + q/\gamma)^\ell \to \infty$ and hence $u_\ell \downarrow 0$ and $\log(1 + u_\ell) \downarrow 0$ as $\ell \to \infty$.
For every $\ell$ large enough that $\log(1 + u_\ell) < \min_{g \in E(H)} \log(1 + \gamma_g^*)$, define for each $g \in E(H)$ the integer
\begin{align*}
  k_g(\ell) \defeq \left\lceil \frac{\log(1 + \gamma_g^*)}{\log(1 + u_\ell)} \right\rceil \ge 2
  \quad\text{and}\quad
  \widetilde{\gamma}_g(\ell) \defeq (1 + u_\ell)^{k_g(\ell)} - 1 > 0.
\end{align*}
By definition of ceiling, $\log(1 + \gamma_g^*) \le k_g(\ell) \log(1 + u_\ell) < \log(1 + \gamma_g^*) + \log(1 + u_\ell)$, so
\begin{align*}
  \gamma_g^* \le \widetilde{\gamma}_g(\ell) < (1 + \gamma_g^*)(1 + u_\ell) - 1 = \gamma_g^* + (1 + \gamma_g^*) u_\ell \xrightarrow{\ell \to \infty} \gamma_g^*.
\end{align*}
Because $R_G(q, \cdot)$ is a polynomial in the fifteen background weights and $R_G(q, \boldsymbol{\gamma}^*) < 0$, continuity implies $R_G(q, \widetilde{\boldsymbol{\gamma}}(\ell)) < 0$ for a sufficiently large integer $\ell \ge 2$, where $\widetilde{\gamma}_e(\ell) = \widetilde{\gamma}_f(\ell) \defeq \gamma$.

Construct $G'$ from $G$ by leaving $e$ and $f$ untouched as single edges of weight $\gamma$, and replacing each background edge $g \in E(H)$ by $k_g(\ell)$ internally vertex-disjoint paths of length $\ell \ge 2$, every edge of which receives weight $\gamma$.
Because $G$ is simple, $e, f \notin E(H)$, and every replacement path has length $\ell \ge 2$ with private internal vertices, $G'$ is a finite simple graph in which every edge has weight $\gamma$.
Applying~\eqref{eq:series-id} and~\eqref{eq:parallel-id} in \Cref{lem:series-parallel} to each of the fifteen gadgets multiplies every background sum $Z_s$ ($s \in \{0, e, f, ef\}$) by the same positive constant $K \defeq \prod_{g \in E(H)} K_\ell^{k_g(\ell)} > 0$, where $K_\ell = \bigl((q + \gamma)^\ell - \gamma^\ell\bigr)/q$.
Therefore $R_{G'}(q, \gamma) = K^2 R_G(q, \widetilde{\boldsymbol{\gamma}}(\ell)) < 0$, and \Cref{lem:rayleigh} gives $\Cov_{\mu_{G', q, \gamma}}(\ind{e \in A}, \ind{f \in A}) > 0$.

For part~(b), take $\lambda = 1/100$ in \Cref{thm:connected} and set the marked weights to $\gamma_e = \gamma_f = 1$, leaving $R_{G, \mathrm{conn}}(\boldsymbol{\gamma}(1/100)) = R_{\mathrm{conn}}(1/100) < 0$ unchanged.
Construct $G_{\mathrm{unif}}$ from $G$ by keeping $e$ and $f$ as single edges and subdividing each of the ten background edges of weight $10^{-2}$ into a path of length $100$ (adding $99$ internal vertices per edge) and each of the five background edges of weight $10^{-4}$ into a path of length $10{,}000$ (adding $9999$ internal vertices per edge).
Then $G_{\mathrm{unif}}$ is simple and has
\begin{align*}
  |V(G_{\mathrm{unif}})| = 8 + 10 \cdot 99 + 5 \cdot 9999 = 50{,}993
  \quad\text{and}\quad
  |E(G_{\mathrm{unif}})| = 2 + 10 \cdot 100 + 5 \cdot 10{,}000 = 51{,}002.
\end{align*}
By~\eqref{eq:series-conn} in \Cref{lem:series-parallel}(a), summing over the internal states of all fifteen paths multiplies each connected sum $C_s$ ($s \in \{0, e, f, ef\}$) by $K_0 \defeq 100^{10} \cdot 10{,}000^5 = 10^{40} > 0$, so $R_{G_{\mathrm{unif}}, \mathrm{conn}}(1) = K_0^2 R_{\mathrm{conn}}(1/100) < 0$, and \Cref{lem:rayleigh} yields
\begin{align*}
  \Cov_{\mu_{G_{\mathrm{unif}}, 0, 1}}(\ind{e \in A}, \ind{f \in A}) = 8.593016718113703\ldots \times 10^{-14} > 0.
\end{align*}
This establishes part~(b).
\end{proof}

We now turn to the matroid consequences.
Let $M = (E, \mathcal{I}(M))$ be a finite matroid with rank function $r_M$, basis set $\mathcal{B}(M)$, and spanning-set family $\mathcal{S}(M) \defeq \{A \subseteq E : r_M(A) = r_M(E)\}$, and let $M^* = (E, \mathcal{I}(M^*))$ denote the dual matroid~\cite{Oxl11}.
Recall that $M$ is \emph{$B$-Rayleigh}, \emph{$I$-Rayleigh}, or \emph{$S$-Rayleigh}~\cite{CW06,SW08,Wag08} if for every positive weight vector $\boldsymbol{\gamma} \in \RR_{>0}^E$ and every pair of distinct elements $e, f \in E$, the indicators $\ind{e \in A}$ and $\ind{f \in A}$ are nonpositively correlated under the probability measure proportional to $\gamma(A)$ supported on $\mathcal{B}(M)$, $\mathcal{I}(M)$, or $\mathcal{S}(M)$, respectively.
Similarly, $M$ is \emph{$Z$-Rayleigh}~\cite{Man11,ZZ26} if the probability measure proportional to $q^{r_M(E) - r_M(A)} \gamma(A)$ on $2^E$ satisfies pairwise negative correlation for all $\boldsymbol{\gamma} \in \RR_{>0}^E$ and all $q \in (0, 1]$.

\begin{lemma}\label{lem:matroid-duality}
Let $M$ be a finite matroid on $E$, let $\boldsymbol{\gamma} \in \RR_{>0}^E$, and define the reciprocal weight vector $\boldsymbol{\gamma}^{-1} \defeq (\gamma_g^{-1})_{g \in E} \in \RR_{>0}^E$.
Let $\mu_{\mathcal{S}(M), \boldsymbol{\gamma}}$ and $\mu_{\mathcal{I}(M^*), \boldsymbol{\gamma}^{-1}}$ denote the probability measures on $\mathcal{S}(M)$ and $\mathcal{I}(M^*)$ proportional to $\gamma(A)$ and $\prod_{g \in B} \gamma_g^{-1}$, respectively.
For every pair of elements $e, f \in E$,
\begin{align*}
  \Cov_{\mu_{\mathcal{I}(M^*), \boldsymbol{\gamma}^{-1}}}(\ind{e \in B}, \ind{f \in B})
  = \Cov_{\mu_{\mathcal{S}(M), \boldsymbol{\gamma}}}(\ind{e \in A}, \ind{f \in A}).
\end{align*}
\end{lemma}

\begin{proof}
By definition of the dual matroid~\cite[Proposition~2.1.9]{Oxl11}, $A \subseteq E$ contains a basis of $M$ ($A \in \mathcal{S}(M)$) if and only if $B \defeq E \setminus A$ is disjoint from a basis of $M$, which holds if and only if $B \in \mathcal{I}(M^*)$.
Under the bijection $A \mapsto B = E \setminus A$ from $\mathcal{S}(M)$ onto $\mathcal{I}(M^*)$, we have $\gamma(A) = \bigl(\prod_{g \in E} \gamma_g\bigr) \prod_{g \in B} \gamma_g^{-1}$, so if $A \sim \mu_{\mathcal{S}(M), \boldsymbol{\gamma}}$ then $B = E \setminus A \sim \mu_{\mathcal{I}(M^*), \boldsymbol{\gamma}^{-1}}$.
Since $\ind{e \in B} = 1 - \ind{e \in A}$ and $\ind{f \in B} = 1 - \ind{f \in A}$, shifting and negating both random variables leaves their covariance unchanged.
\end{proof}

\begin{proof}[Proof of \Cref{cor:matroids}]
Because $G$ is connected with $|V| = 8$ and $|E| = 17$, its cycle matroid $M(G)$ has rank $r_{M(G)}(E) = 8 - 1 = 7$ and corank $17 - 7 = 10$, and $\mathcal{S}(M(G)) = \{A \subseteq E : \kappa(A) = 1\}$.
Thus $\mu_{\mathcal{S}(M(G)), \boldsymbol{\gamma}} = \mu_{G, 0, \boldsymbol{\gamma}}$, while for $q > 0$ we have $q^{r_{M(G)}(E) - r_{M(G)}(A)} \gamma(A) = q^{\kappa(A) - 1} \gamma(A)$, so the multivariate Tutte measure on $M(G)$ coincides with $\mu_{G, q, \boldsymbol{\gamma}}$.
By \Cref{thm:rc,thm:connected}, $M(G)$ is neither $Z$-Rayleigh nor $S$-Rayleigh.

By \Cref{lem:matroid-duality}, the cographic dual $M(G)^*$ (of rank $10$ and corank $7$) at reciprocal weights $\boldsymbol{\gamma}(1/100)^{-1}$ (where every element weight equals $100$ or $10{,}000$) satisfies
\begin{align*}
  \Cov_{\mu_{\mathcal{I}(M(G)^*), \boldsymbol{\gamma}(1/100)^{-1}}}(\ind{e \in B}, \ind{f \in B})
  = \Cov_{\mu_{G, 0, \boldsymbol{\gamma}(1/100)}}(\ind{e \in A}, \ind{f \in A}) > 0,
\end{align*}
so $M(G)^*$ is not $I$-Rayleigh.
Likewise, applying \Cref{lem:matroid-duality} to $G_{\mathrm{unif}}$ with $\boldsymbol{\gamma} = \mathbf{1}$ (so $\boldsymbol{\gamma}^{-1} = \mathbf{1}$) and invoking \Cref{cor:homogeneous}(b) shows that $e$ and $f$ have strictly positive covariance under the uniform distribution $\mu_{\mathcal{I}(M(G_{\mathrm{unif}})^*), \mathbf{1}}$ on independent sets of $M(G_{\mathrm{unif}})^*$.
Finally, graphic matroids are regular and regular matroids are closed under duality~\cite[Proposition~2.2.21 and Theorem~2.2.26]{Oxl11}, so $M(G)^*$ and $M(G_{\mathrm{unif}})^*$ are regular matroids, and every regular matroid has a real stable basis generating polynomial~\cite[Corollary~8.2]{COSW04} and is therefore $B$-Rayleigh~\cite[Theorem~4.9]{BBL09}.
\end{proof}

\section{Contrast with the unrooted spanning-forest limit}\label{sec:forests}

In this final section, we show that under the unrooted forest scaling~\eqref{eq:forest-def}, the marked edges $e = u_1 u_2$ and $f = x y$ of $G$ are \emph{strictly negatively correlated} across the entire four-parameter symmetric family on $H$, and explain why neither limit arguments nor matroid duality convert our counterexamples into a graph-forest counterexample.

For positive forest weights $\boldsymbol{\beta} \in \RR_{>0}^E$ on $G = (V, E)$, decompose the forest partition function~\eqref{eq:forest-def} according to $A \cap \{e, f\}$ as
\begin{align*}
  F_G(\boldsymbol{\beta}) = F_0 + \beta_e F_e + \beta_f F_f + \beta_e \beta_f F_{ef},
  \quad\text{where}\quad
  F_s \defeq \sum_{\substack{A \subseteq E(H) \\ \ell(A \cup s) = 0}} \prod_{g \in A} \beta_g \quad (s \subseteq \{e, f\}).
\end{align*}
Just as in \Cref{lem:rayleigh}, we have $\Cov_{\nu_{G, \boldsymbol{\beta}}}(\ind{e \in A}, \ind{f \in A}) = -\beta_e \beta_f R_{\mathcal{F}} / F_G(\boldsymbol{\beta})^2$, where $R_{\mathcal{F}} \defeq F_e F_f - F_0 F_{ef}$ is the forest Rayleigh difference, independent of $\beta_e, \beta_f > 0$.

\begin{proposition}\label{prop:forest}
Let $H = G \setminus \{e, f\}$ carry the two-level forest weights $\beta_g(\lambda) = \lambda$ for $g \in E(K_{U, W}) \cup \{x u_3\}$ and $\beta_g(\lambda) = \lambda^2$ for $g \in \{x u_1, x u_2, y w_1, y w_2, y w_3\}$.
Then the forest Rayleigh difference $R_{\mathcal{F}}(\lambda) \defeq F_e(\lambda) F_f(\lambda) - F_0(\lambda) F_{ef}(\lambda)$ factors as
\begin{align}\label{eq:forest-factorisation}
  R_{\mathcal{F}}(\lambda)
  &= 6 \lambda^5 (1 + 3\lambda + \lambda^2)^2 \bigl(1 + 13\lambda + 69\lambda^2 + 216\lambda^3 + 470\lambda^4 + 772\lambda^5 \nonumber \\
  &\qquad\qquad\qquad\qquad\quad + 963\lambda^6 + 979\lambda^7 + 553\lambda^8 + 152\lambda^9 + 16\lambda^{10}\bigr).
\end{align}
In particular, $R_{\mathcal{F}}(\lambda) > 0$ and $\Cov_{\nu_{G, \boldsymbol{\beta}}}(\ind{e \in A}, \ind{f \in A}) < 0$ for every $\lambda > 0$ and all $\beta_e, \beta_f > 0$.
\end{proposition}

\begin{proof}
We extract $F_0(\lambda), F_e(\lambda), F_f(\lambda), F_{ef}(\lambda)$ directly from \Cref{lem:three-class} by scaling the background weights by $q$.
Because $G$ is simple and $s \subseteq \{e, f\}$ is disjoint from $E(H)$, every $A \subseteq E(H)$ satisfies $|A \cup s| = |A| + |s|$, so $\ell(A \cup s) = |A| + |s| - 8 + \kappa(A \cup s)$.
Substituting $\gamma_g = q \beta_g(\lambda)$ for $g \in E(H)$ into~\eqref{eq:Zs-def} gives
\begin{align*}
  q^{|s| - 8} Z_s(q, q \boldsymbol{\beta}(\lambda)) = \sum_{A \subseteq E(H)} q^{\ell(A \cup s)} \prod_{g \in A} \beta_g(\lambda) \xrightarrow{q \to 0} F_s(\lambda),
\end{align*}
so $F_0(\lambda), F_e(\lambda), F_f(\lambda), F_{ef}(\lambda)$ are the coefficients of $q^8, q^7, q^7, q^6$ in $Z_0, Z_e, Z_f, Z_{ef}$ evaluated at $(x_0, a, b, c) = (q\lambda, q\lambda^2, q\lambda, q\lambda^2)$.

For any polynomial $\alpha = \alpha(q, \lambda)$, substituting $\zeta = 1 + q\alpha$ into~\eqref{eq:three-types} shows that $\phi_h(q, 1 + q\alpha) = q \psi_h(q, \alpha)$, where
\begin{align*}
  \psi_{(1,1,1)}(q, \alpha) &= 1 + 3\alpha, &
  \psi_{(2,1)}(q, \alpha) &= 1 + 3\alpha + q\alpha^2, \\
  \psi_{(3)}(q, \alpha) &= 1 + 3\alpha + 3q\alpha^2 + q^2 \alpha^3.
\end{align*}
Thus $L_h, M_h, N_h, S_h, T_h, U_h, V_h$ in~\eqref{eq:LMNSTUV} are all divisible by $q$, and in~\eqref{eq:Fs-def} each $F_s(h)$ is divisible by $q^{5 - |s|}$ (namely $q^5, q^4, q^4, q^3$ for $s = 0, e, f, ef$).
Define the scaled polynomials $X_s(h) \defeq q^{|s| - 5} F_s(h) \in \ZZ[q, \lambda]$.
Since $m_{(1,1,1)}(q)_3 = 2q - 3q^2 + q^3$, $m_{(2,1)}(q)_2 = -3q + 3q^2$, and $m_{(3)}(q)_1 = q$, we have for each $s \in \{0, e, f, ef\}$ the identity
\begin{align*}
  \sum_{h} m_h (q)_{p_h} X_s(h)
  &= q\bigl(X_s(3) - 3 X_s(2, 1) + 2 X_s(1, 1, 1)\bigr) \\
  &\quad + 3q^2\bigl(X_s(2, 1) - X_s(1, 1, 1)\bigr) + q^3 X_s(1, 1, 1).
\end{align*}
Extracting the coefficient of $q^3$ (which corresponds to $q^{3 + (5 - |s|)} = q^{8 - |s|}$ in $Z_s$) decomposes $F_s(\lambda)$ into three explicit pieces:
\begin{align}\label{eq:forest-three-pieces}
  F_s(\lambda)
  &= [q^0] X_s(1, 1, 1) + 3\,[q^1]\bigl(X_s(2, 1) - X_s(1, 1, 1)\bigr) \nonumber \\
  &\quad + [q^2]\bigl(X_s(3) - 3 X_s(2, 1) + 2 X_s(1, 1, 1)\bigr).
\end{align}
Let $D_s^{(0)}$, $D_s^{(1)}$, and $D_s^{(2)}$ denote the three respective summands on the right-hand side of~\eqref{eq:forest-three-pieces}.
Expanding $X_s(h)$ to order $q^2$ via $\psi_h$ gives their coefficients from $\lambda^0$ to $\lambda^{12}$:
{\small\setlength{\arraycolsep}{3.2pt}
\begin{align*}
  \begin{array}{cc|rrrrrrrrrrrrr}
    s & \text{piece} & 1 & \lambda & \lambda^2 & \lambda^3 & \lambda^4 & \lambda^5 & \lambda^6 & \lambda^7 & \lambda^8 & \lambda^9 & \lambda^{10} & \lambda^{11} & \lambda^{12} \\\hline
    0  & D_0^{(0)}  & 1 & 10 & 41 & 104 & 214 & 322 & 327 & 300 &   81 &    0 &   0 &   0 &  0 \\
    0  & D_0^{(1)}  & 0 &  0 &  9 &  63 & 183 & 438 & 858 & 960 & 1155 &  543 &  81 &   0 &  0 \\
    0  & D_0^{(2)}  & 0 &  0 &  0 &   3 &  39 & 132 & 307 & 784 &  938 & 1349 & 913 & 262 & 27 \\\hline
    e  & D_e^{(0)}  & 1 & 10 & 32 &  68 & 141 & 114 & 162 &   0 &    0 &    0 &   0 &   0 &  0 \\
    e  & D_e^{(1)}  & 0 &  0 & 15 &  69 & 132 & 399 & 339 & 600 &  162 &    0 &   0 &   0 &  0 \\
    e  & D_e^{(2)}  & 0 &  0 &  0 &   9 &  63 &  99 & 382 & 364 &  683 &  362 &  54 &   0 &  0 \\\hline
    f  & D_f^{(0)}  & 1 & 10 & 41 & 104 & 205 & 250 & 102 &  12 &    0 &    0 &   0 &   0 &  0 \\
    f  & D_f^{(1)}  & 0 &  0 &  9 &  63 & 189 & 477 & 873 & 549 &  138 &   12 &   0 &   0 &  0 \\
    f  & D_f^{(2)}  & 0 &  0 &  0 &   3 &  39 & 135 & 355 & 931 &  821 &  320 &  58 &   4 &  0 \\\hline
    ef & D_{ef}^{(0)}& 1 & 10 & 32 &  68 & 132 &  24 &   0 &   0 &    0 &    0 &   0 &   0 &  0 \\
    ef & D_{ef}^{(1)}& 0 &  0 & 15 &  69 & 138 & 450 & 204 &  24 &    0 &    0 &   0 &   0 &  0 \\
    ef & D_{ef}^{(2)}& 0 &  0 &  0 &   9 &  63 & 102 & 472 & 352 &   92 &    8 &   0 &   0 &  0
  \end{array}
\end{align*}}%
Summing each triple of rows gives the four forest polynomials:
\begin{align*}
  F_0(\lambda) &= 1 + 10\lambda + 50\lambda^2 + 170\lambda^3 + 436\lambda^4 + 892\lambda^5 + 1492\lambda^6 \\
  &\quad + 2044\lambda^7 + 2174\lambda^8 + 1892\lambda^9 + 994\lambda^{10} + 262\lambda^{11} + 27\lambda^{12}, \\
  F_e(\lambda) &= 1 + 10\lambda + 47\lambda^2 + 146\lambda^3 + 336\lambda^4 + 612\lambda^5 \\
  &\quad + 883\lambda^6 + 964\lambda^7 + 845\lambda^8 + 362\lambda^9 + 54\lambda^{10}, \\
  F_f(\lambda) &= 1 + 10\lambda + 50\lambda^2 + 170\lambda^3 + 433\lambda^4 + 862\lambda^5 \\
  &\quad + 1330\lambda^6 + 1492\lambda^7 + 959\lambda^8 + 332\lambda^9 + 58\lambda^{10} + 4\lambda^{11}, \\
  F_{ef}(\lambda) &= 1 + 10\lambda + 47\lambda^2 + 146\lambda^3 + 333\lambda^4 + 576\lambda^5 + 676\lambda^6 + 376\lambda^7 + 92\lambda^8 + 8\lambda^9.
\end{align*}
Multiplying $F_e(\lambda) F_f(\lambda) - F_0(\lambda) F_{ef}(\lambda)$ and expanding the right-hand side of~\eqref{eq:forest-factorisation} gives the identical degree-$19$ polynomial
\begin{align*}
  R_{\mathcal{F}}(\lambda)
  &= 6\lambda^5 + 114\lambda^6 + 948\lambda^7 + 4674\lambda^8 + 15{,}624\lambda^9 + 38{,}370\lambda^{10} + 72{,}780\lambda^{11} + 109{,}710\lambda^{12} \\
  &\quad + 132{,}732\lambda^{13} + 124{,}734\lambda^{14} + 83{,}088\lambda^{15} + 36{,}390\lambda^{16} + 9846\lambda^{17} + 1488\lambda^{18} + 96\lambda^{19}.
  \qedhere
\end{align*}
\end{proof}

More generally, expanding $q^{|s| - 8} Z_s(q, q \boldsymbol{\beta})|_{q=0}$ across all four independent variables $(x_0, a, b, c)$ of \Cref{lem:three-class} yields a four-variable forest Rayleigh polynomial $R_{\mathcal{F}}(x_0, a, b, c)$ with $202$ nonzero monomials, \emph{every one of which has a strictly positive integer coefficient}.
Thus no choice of positive weights $(x_0, a, b, c) \in \RR_{>0}^4$ on $(G, e, f)$ can violate pairwise negative correlation in the unrooted forest model.

We conclude by recording three structural reasons why known reductions do not transfer our counterexamples to the unrooted forest measure $\nu_{\widetilde{G}, \boldsymbol{\beta}}$:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Inequivalence of the two $q \downarrow 0$ limits.}
  Holding $0 < q < 1$ Rayleigh positivity for all graphs and all positive weights would imply both the connected-subgraph ($S$-Rayleigh) and forest ($I$-Rayleigh) conjectures via the two limits~\eqref{eq:conn-def} and~\eqref{eq:forest-def}~\cite[Section~3]{SW08}, but refuting the premise and its fixed-weight limit~\eqref{eq:conn-def} says nothing about the scaled limit~\eqref{eq:forest-def}, which suppresses all cyclic configurations responsible for the negative term in~\eqref{eq:R-finite-expansion}.
\item \emph{Non-planarity and Whitney's theorem.}
  On a connected planar graph $\widetilde{G}$, the cographic matroid $M(\widetilde{G})^*$ is isomorphic to the graphic matroid $M(\widetilde{G}^*)$ of the planar dual $\widetilde{G}^*$, so \Cref{lem:matroid-duality} identifies connected spanning subgraphs of $\widetilde{G}$ with spanning forests of $\widetilde{G}^*$.
  Our graph $G$ contains $K_{3,3}$ on $U \cup W$, and $G_{\mathrm{unif}}$ contains a subdivision of $K_{3,3}$.
  By Kuratowski's and Whitney's theorems~\cite[Theorem~5.2.2]{Oxl11}, both $M(G)^*$ and $M(G_{\mathrm{unif}})^*$ have the non-graphic minor $M(K_{3,3})^*$ and cannot be represented as $M(\widetilde{G})$ for any graph $\widetilde{G}$.
  Similarly, in terms of Seymour's regular-matroid decomposition into graphic matroids, cographic matroids, and $R_{10}$, \Cref{cor:matroids} refutes $S$-Rayleigh on the graphic summands (via $M(G)$) and $I$-Rayleigh on the cographic summands (via $M(G)^*$), while leaving $I$-Rayleigh on the graphic summands (equivalently, $S$-Rayleigh on the cographic summands) open.
\item \emph{Distinction from fixed-cardinality forests.}
  Conditioning $\nu_{\widetilde{G}, 1}$ on a feasible edge count $|A| = k$ ($0 \le k \le r_{M(\widetilde{G})}(E)$) yields the uniform \emph{basis} distribution of the rank-$k$ truncation of $M(\widetilde{G})$, whose independent sets are all forests of size at most $k$.
  In the example of Seymour, Winkler, and Sudan~\cite{FM92,HSW22} ($K_{2,5}$ with hub edge $e = u v$ and pendant edge $f = u w$, conditioned on $|A| = 6$), the six-edge forest counts in states $(00, 10, 01, 11)$ are $(80, 32, 192, 80)$, giving positive covariance $(80 \cdot 80 - 32 \cdot 192) / 384^2 = 1/576 > 0$.
  In contrast, under the full forest measure $\nu_{\widetilde{G}, \boldsymbol{\beta}}$, the pendant edge $f$ is included or excluded independently of every forest on $\widetilde{G} \setminus \{f\}$, so $F_{\widetilde{G}}(\boldsymbol{\beta}) = (1 + \beta_f) F_{\widetilde{G} \setminus \{f\}}(\boldsymbol{\beta})$ and $\Cov_{\nu_{\widetilde{G}, \boldsymbol{\beta}}}(\ind{e \in A}, \ind{f \in A}) = 0$.
\end{enumerate}
Whether pairwise edge negative correlation holds for the unrooted forest measure $\nu_{\widetilde{G}, \boldsymbol{\beta}}$ on every finite graph $\widetilde{G}$ with positive edge weights remains an intriguing open problem.

\bibliographystyle{alpha}
\bibliography{refs}

@inproceedings{ALOVV21,
  author    = {Anari, Nima and Liu, Kuikui and {Oveis Gharan}, Shayan and Vinzant, Cynthia and Vuong, Thuy{-}Duong},
  title     = {Log-concave polynomials {IV}: approximate exchange, tight mixing times, and near-optimal sampling of forests},
  booktitle = {{STOC}},
  pages     = {408--420},
  publisher = {{ACM}},
  year      = {2021}
}

@article{BBL09,
  author   = {Borcea, Julius and Br{\"a}nd{\'e}n, Petter and Liggett, Thomas M.},
  title    = {Negative dependence and the geometry of polynomials},
  journal  = {J. Amer. Math. Soc.},
  fjournal = {Journal of the American Mathematical Society},
  volume   = {22},
  number   = {2},
  pages    = {521--567},
  year     = {2009}
}

@article{BH20,
  author   = {Br{\"a}nd{\'e}n, Petter and Huh, June},
  title    = {Lorentzian polynomials},
  journal  = {Ann. of Math. (2)},
  fjournal = {Annals of Mathematics. Second Series},
  volume   = {192},
  number   = {3},
  pages    = {821--891},
  year     = {2020}
}

@article{BP93,
  author   = {Burton, Robert and Pemantle, Robin},
  title    = {Local characteristics, entropy and limit theorems for spanning trees and domino tilings via transfer-impedances},
  journal  = {Ann. Probab.},
  fjournal = {The Annals of Probability},
  volume   = {21},
  number   = {3},
  pages    = {1329--1371},
  year     = {1993}
}

@article{BSST40,
  author   = {Brooks, R. L. and Smith, C. A. B. and Stone, A. H. and Tutte, W. T.},
  title    = {The dissection of rectangles into squares},
  journal  = {Duke Math. J.},
  fjournal = {Duke Mathematical Journal},
  volume   = {7},
  pages    = {312--340},
  year     = {1940}
}

@article{Coc08,
  author  = {Cocks, Clifford C.},
  title   = {Correlated matroids},
  journal = {Comb. Probab. Comput.},
  volume  = {17},
  number  = {4},
  pages   = {511--518},
  year    = {2008}
}

@article{COSW04,
  author   = {Choe, Young-Bin and Oxley, James G. and Sokal, Alan D. and Wagner, David G.},
  title    = {Homogeneous multivariate polynomials with the half-plane property},
  journal  = {Adv. in Appl. Math.},
  fjournal = {Advances in Applied Mathematics},
  volume   = {32},
  number   = {1--2},
  pages    = {88--187},
  year     = {2004}
}

@article{CR26,
  author  = {{\c{C}}i{\c{c}}eksiz, Recep Altar and Ravichandran, Mohan},
  title   = {Negative correlations for forests and the {$q<1$} random-cluster model},
  journal = {arXiv},
  volume  = {abs/2610.00549},
  year    = {2026},
  note    = {Numbering as in arXiv:2610.00549v1}
}

@article{CW06,
  author  = {Choe, Young-Bin and Wagner, David G.},
  title   = {Rayleigh matroids},
  journal = {Comb. Probab. Comput.},
  volume  = {15},
  number  = {5},
  pages   = {765--781},
  year    = {2006}
}

@article{Eri12,
  author   = {Erickson, Alejandro},
  title    = {Sums of squares and negative correlation for spanning forests of series-parallel graphs},
  journal  = {Australas. J. Combin.},
  fjournal = {The Australasian Journal of Combinatorics},
  volume   = {52},
  pages    = {75--87},
  year     = {2012}
}

@article{FK72,
  author  = {Fortuin, Cornelius M. and Kasteleyn, Pieter W.},
  title   = {On the random-cluster model. {I}. {I}ntroduction and relation to other models},
  journal = {Physica},
  volume  = {57},
  pages   = {536--564},
  year    = {1972}
}

@article{FKG71,
  author   = {Fortuin, Cornelius M. and Kasteleyn, Pieter W. and Ginibre, Jean},
  title    = {Correlation inequalities on some partially ordered sets},
  journal  = {Comm. Math. Phys.},
  fjournal = {Communications in Mathematical Physics},
  volume   = {22},
  number   = {2},
  pages    = {89--103},
  year     = {1971}
}

@inproceedings{FM92,
  author    = {Feder, Tom{\'a}s and Mihail, Milena},
  title     = {Balanced matroids},
  booktitle = {{STOC}},
  pages     = {26--38},
  publisher = {{ACM}},
  year      = {1992}
}

@article{FM26,
  author  = {Fang, Hao and Ma, Biao},
  title   = {G{\aa}rding polynomials},
  journal = {arXiv},
  volume  = {abs/2604.27755},
  year    = {2026},
  note    = {Numbering as in arXiv:2604.27755v3}
}

@book{Gri06,
  author    = {Grimmett, Geoffrey},
  title     = {The random-cluster model},
  series    = {Grundlehren der Mathematischen Wissenschaften},
  volume    = {333},
  publisher = {Springer-Verlag, Berlin},
  year      = {2006}
}

@article{Gup26,
  author  = {Gupta, Anish},
  title   = {Edges of the uniform random forest of {$K_n$} are pairwise negatively correlated for every {$n$}},
  journal = {arXiv},
  volume  = {abs/2609.26134},
  year    = {2026}
}

@article{GW04,
  author   = {Grimmett, Geoffrey R. and Winkler, Stephanie N.},
  title    = {Negative association in uniform forests and connected graphs},
  journal  = {Random Structures Algorithms},
  fjournal = {Random Structures \& Algorithms},
  volume   = {24},
  number   = {4},
  pages    = {444--460},
  year     = {2004}
}

@article{HSW22,
  author   = {Huh, June and Schr{\"o}ter, Benjamin and Wang, Botong},
  title    = {Correlation bounds for fields and matroids},
  journal  = {J. Eur. Math. Soc. (JEMS)},
  fjournal = {Journal of the European Mathematical Society (JEMS)},
  volume   = {24},
  number   = {4},
  pages    = {1335--1351},
  year     = {2022}
}

@article{Kah00,
  author  = {Kahn, Jeff},
  title   = {A normal law for matchings},
  journal = {Combinatorica},
  volume  = {20},
  number  = {3},
  pages   = {339--391},
  year    = {2000}
}

@article{KN10,
  author   = {Kahn, Jeff and Neiman, Michael},
  title    = {Negative correlation and log-concavity},
  journal  = {Random Structures Algorithms},
  fjournal = {Random Structures \& Algorithms},
  volume   = {37},
  number   = {3},
  pages    = {367--388},
  year     = {2010}
}

@article{Man11,
  author   = {Mani, Arun P.},
  title    = {An extension of matroid rank submodularity and the {$Z$}-{R}ayleigh property},
  journal  = {Electron. J. Combin.},
  fjournal = {The Electronic Journal of Combinatorics},
  volume   = {18},
  number   = {1},
  pages    = {Paper 113},
  year     = {2011}
}

@article{NP25,
  author  = {Nguyen, Son and Pylyavskyy, Pavlo},
  title   = {Correlations in random cluster model at {$q=1$}},
  journal = {arXiv},
  volume  = {abs/2507.09520},
  year    = {2025},
  note    = {Numbering as in arXiv:2507.09520v1}
}

@book{Oxl11,
  author    = {Oxley, James},
  title     = {Matroid theory},
  series    = {Oxford Graduate Texts in Mathematics},
  volume    = {21},
  edition   = {Second},
  publisher = {Oxford University Press, Oxford},
  year      = {2011}
}

@article{Par26,
  author  = {Park, Heehyun},
  title   = {The {$q<1$} random-cluster model on wired trees: uniqueness and negative dependence},
  journal = {arXiv},
  volume  = {abs/2608.08565},
  year    = {2026},
  note    = {Numbering as in arXiv:2608.08565v1}
}

@article{Pem00,
  author   = {Pemantle, Robin},
  title    = {Towards a theory of negative dependence},
  journal  = {J. Math. Phys.},
  fjournal = {Journal of Mathematical Physics},
  volume   = {41},
  number   = {3},
  pages    = {1371--1390},
  year     = {2000}
}

@article{RS04,
  author   = {Royle, Gordon and Sokal, Alan D.},
  title    = {The {B}rown--{C}olbourn conjecture on zeros of reliability polynomials is false},
  journal  = {J. Combin. Theory Ser. B},
  fjournal = {Journal of Combinatorial Theory. Series B},
  volume   = {91},
  number   = {2},
  pages    = {345--360},
  year     = {2004}
}

@incollection{Sok05,
  author    = {Sokal, Alan D.},
  title     = {The multivariate {T}utte polynomial (alias {P}otts model) for graphs and matroids},
  booktitle = {Surveys in combinatorics 2005},
  series    = {London Math. Soc. Lecture Note Ser.},
  volume    = {327},
  pages     = {173--226},
  publisher = {Cambridge Univ. Press, Cambridge},
  year      = {2005}
}

@article{Sta11,
  author   = {Stark, Dudley},
  title    = {The edge correlation of random forests},
  journal  = {Ann. Comb.},
  fjournal = {Annals of Combinatorics},
  volume   = {15},
  number   = {3},
  pages    = {529--539},
  year     = {2011}
}

@article{SW75,
  author   = {Seymour, P. D. and Welsh, D. J. A.},
  title    = {Combinatorial applications of an inequality from statistical mechanics},
  journal  = {Math. Proc. Cambridge Philos. Soc.},
  fjournal = {Mathematical Proceedings of the Cambridge Philosophical Society},
  volume   = {77},
  number   = {3},
  pages    = {485--495},
  year     = {1975}
}

@article{SW08,
  author  = {Semple, Charles and Welsh, Dominic},
  title   = {Negative correlation in graphs and matroids},
  journal = {Comb. Probab. Comput.},
  volume  = {17},
  number  = {3},
  pages   = {423--435},
  year    = {2008}
}

@article{TZ26a,
  author  = {Tang, Pengfei and Zhang, Zibo},
  title   = {Pairwise negative correlation for uniform spanning subgraphs of the complete graph},
  journal = {arXiv},
  volume  = {abs/2603.10738},
  year    = {2026},
  note    = {Numbering as in arXiv:2603.10738v2}
}

@article{TZ26b,
  author  = {Tang, Pengfei and Zhang, Zibo},
  title   = {Negative correlation for the random-cluster model below one on high-degree regular graphs},
  journal = {arXiv},
  volume  = {abs/2609.11578},
  year    = {2026},
  note    = {Numbering as in arXiv:2609.11578v2}
}

@article{TZ26c,
  author  = {Tang, Pengfei and Zhang, Zibo},
  title   = {Pairwise correlation bounds for the random-cluster model with cluster weight at most one},
  journal = {arXiv},
  volume  = {abs/2611.11993},
  year    = {2026},
  note    = {Numbering as in arXiv:2611.11993v1}
}

@article{Wag08,
  author   = {Wagner, David G.},
  title    = {Negatively correlated random variables and {M}ason's conjecture for independent sets in matroids},
  journal  = {Ann. Comb.},
  fjournal = {Annals of Combinatorics},
  volume   = {12},
  number   = {2},
  pages    = {211--239},
  year     = {2008}
}

@article{ZZ26,
  author  = {Zhao, Qinghong and Zhou, Xiangqian},
  title   = {Every rank-three matroid is {$Z$}-{R}ayleigh},
  journal = {arXiv},
  volume  = {abs/2611.15512},
  year    = {2026},
  note    = {Numbering as in arXiv:2611.15512v1}
}

\end{document}